\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143A52}
\definecolor{sea}{HTML}{006D69}
\definecolor{rust}{HTML}{A94722}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdftitle={The pointed Witt group in three-dimensional quantum cellular automata},pdfauthor={Shixiong Xu and Bowen Yang}}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{sea}}{\thesubsection}{.7em}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\renewcommand*\l@section[2]{\addvspace{2.5pt}\@dottedtocline{1}{0pt}{2em}{#1}{#2}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Wpt}{\mathcal W_{\mathrm{pt}}}

\newcommand{\HH}{\mathcal H}
\title{The pointed Witt group in three-dimensional quantum cellular automata}
\author{Shixiong Xu \and Bowen Yang}
\date{December 15, 2026}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The pointed Witt group in three-dimensional\\[4pt]
quantum cellular automata\par}
\vspace{12pt}
{\large Shixiong Xu \qquad Bowen Yang}\par
\vspace{6pt}
{\small December 15, 2026}
\end{center}

\begin{abstract}
We embed the pointed Witt group in the group of three-dimensional
quantum cellular automata modulo stable finite-depth unitary circuits.
We determine which classes admit Clifford representatives and prove
that the semion and $U(1)_4$ pumps each have order eight.
\end{abstract}

\section{Introduction}

A three-dimensional quantum cellular automaton (QCA) can translate
one tensor factor of each lattice plane to the next plane while
fixing its commutant. We call this operation a \emph{pump}. Which
stacks of pumps can be implemented by finite-depth circuits of
arbitrary local unitaries, after adding idle spins?

Two recent nontriviality results motivate this question. Yang
\cite[Theorems~4.12 and~6.11]{Y} introduced a boundary-swap invariant and
used it to detect a family of three-dimensional Clifford QCAs at
every odd prime. Kwan, Long and Haah \cite[Theorem~1.1]{KLH3}
proved nontriviality of the three-fermion QCA of Haah, Fidkowski
and Hastings \cite{HFH}. We determine all stacking relations among
these classes and the semion and $U(1)_4$ pumps.

The first difficulty already appears with two copies of the
three-state graph pump $x_{3,1}$. Yang's invariant detects one
copy and vanishes on two \cite[Remark~7.2]{Y}. We show that a
trivialization of the double would force a nonzero solution of
$a^2+b^2=0$ over $\F_3$. The obstruction comes from the charges
on the line where a second cut meets the boundary plane. It applies
simultaneously at all odd primes and to a binary graph at the prime
two. For the semion and $U(1)_4$ pumps the doubles agree, and we
distinguish the two pumps by computing their boundary swaps.

\subsection{The results}

We work throughout with the adjoint-preserving theory of Ji and Yang
\cite[\S5]{JY}. Put
\[
 G_d=\pi_0\mathbf Q^*(\Z^d)=Q^*(\Z^d)/C^*(\Z^d).
\]
The quotient allows stabilization by identity automorphisms of
sitewise finite matrix systems. There is no uniform bound on those
dimensions. Circuit depth and gate diameter are uniformly bounded.
We impose no translation symmetry on an equivalence.

Write $\Wpt$ for the Witt group of finite metric groups. Its summand
$\Wpt(p)$ is represented by metric groups of $p$-power order. For
odd $p$ this is the Witt group $W(\F_p)$ of nonsingular quadratic
forms over $\F_p$. To fix conventions we send the line $\langle k\rangle$
to the metric group on $\Z/p$ with quadratic function
$a\mapsto\exp(-2\pi i k a^2/p)$. Write
\[
 S=[\Z/2,a\mapsto i^{a^2}],\qquad
 U=[\Z/4,a\mapsto \exp(\pi i a^2/4)] .
\]
These generate $\Wpt(2)$. We recall the relevant relations below.

A pump translates the chosen factor toward the positive last axis
and fixes its commutant. Use $x_{p,k}$ for the pumps of the graphs
of \cite[\S6]{Y}, and $s,u$ for the unbarred semion and $U(1)_4$
pumps of \cite{S}. The precise conventions are in
Sections~\ref{sec:net} and~\ref{sec:hops}. Write $f$ for the binary
graph pump of Section~\ref{sec:net}.

\begin{theorem}\label{thm:embedding}
There is an injective homomorphism $\iota:\Wpt\to G_3$ given by
\[
       S\longmapsto s,\qquad U\longmapsto u,\qquad
       \langle k\rangle_p\longmapsto x_{p,k}\quad(p\text{ odd}).
\]
Its image $\HH$ has the decomposition
\begin{equation}\label{eq:global}
 \HH\simeq\Z/8\oplus\Z/2
 \oplus\bigoplus_{p\equiv1\ (4)}(\Z/2)^2
 \oplus\bigoplus_{p\equiv3\ (4)}\Z/4 ,
\end{equation}
where the last two sums are over primes. The first two generators
can be taken to be $u$ and $s-u$. In particular
\[
                   2u=2s,\qquad 4u=4s=f\ne0,\qquad 2f=0 .
\]
For Yang's boundary-swap homomorphism $I$ \cite{Y} one has
$I(\iota([M,q]))=[|M|]$ in
$V=\Q_{>0}^{\times}/(\Q_{>0}^{\times})^2$.
\end{theorem}

The assignment specifies particular lattice representatives. We
do not assume that two realizations of the same anyon data have
isomorphic local algebras. Whether $\HH=G_3$ remains open.

Let $C_d^{\rm W}$ be the image in $G_d$ of the QCAs normalizing
the Weyl operators of arbitrary sitewise finite abelian groups up
to scalar phases. The on-site groups may vary without bound.
Let $C(d,p)$ denote the prime-dimensional translation-invariant
Clifford group of \cite{H}, allowing stabilization, passage to
coarser translations, Clifford circuits and shifts.

\begin{theorem}\label{thm:image}
The map $\bigoplus_p C(3,p)\to G_3$ is injective. Its image is
\[
 C_3^{\rm W}=\langle f\rangle\oplus\bigoplus_{p>2}\iota(W(\F_p)).
\]
In particular $\HH/C_3^{\rm W}\simeq\Z/4\oplus\Z/2$. In every
even dimension $d\ge2$ one has $C_d^{\rm W}=0$.
\end{theorem}

We also study the ambient group with finite data. A planar
factorization is encoded by two commuting families of local matrix
algebras with a local reconstruction rule. Sections~\ref{sec:cert}
and~\ref{sec:tori} give finite tests for a proposed relation and
a size and range theorem on tori. In particular, on an $L\times L$
torus a nonzero class admits an equivariant tensor decomposition,
yet any tensor decomposition after stabilization must have support
radius at least $(L-2)/4$ for $L\ge5$. The size of the auxiliary
matrix systems in a relation remains unbounded. In particular, the
presentation supplies no decision procedure for inequivalence.
An application of the same exchange operation one dimension higher
is given in Appendix~\ref{sec:fourdim}.

\subsection{Context and proof strategy}

Haah's boundary algebra construction \cite{ISA} replaces a bulk
QCA by an invertible algebra on a hyperplane. To use this
correspondence in the stable circuit group of Ji and Yang \cite{JY},
we rely on two results of Kwan, Long and Haah
\cite[Theorem~6.1, Remark~6.2 and Corollary~6.5]{KLH2}.
Their hole theorem implies that QCAs agreeing on a half-space
represent the same stable class. Their shift theorem makes shifts
trivial in dimensions at least two. Their results on local matrix
factorization and periodization \cite[Proposition~4.65 and
Theorem~4.66]{KLH2} also enter Sections~\ref{sec:cert} and~\ref{sec:tori}.

Yang's construction \cite{Y} exchanges two copies of the boundary
factor on a half-plane. The square of this truncated exchange acts
along a strip. Its one-dimensional index, in the sense of Gross,
Nesme, Vogts and Werner \cite{GNVW}, gives a well-defined square
class. For the odd-prime graph algebras of \cite{Haah3,odd,Y},
Yang's computation recovers the dimension of each form modulo two.
Our calculations in Sections~\ref{sec:hops}--\ref{sec:u4} give
$I(s)=[2]$ and $I(u)=[1]$ for the microscopic factors of Chen
et al.\ \cite{S}, building on the semion construction of Shirley
et al.\ \cite{Shirley}. Chen et al.\ also proved eightfold
cancellation for the semion.

To detect the even-dimensional classes, Sections~\ref{sec:collar}--\ref{sec:obstruction}
extract a Lagrangian subgroup from a finite collar of the doubled
edge. This argument proves nontriviality of our binary graph
directly. Section~\ref{sec:witt} combines the collar obstruction
with the swap computations to prove Theorem~\ref{thm:embedding}.
In Section~\ref{sec:weyl} we use Haah's Clifford classification
\cite{H} and the nontriviality theorem of Kwan, Long and Haah
\cite{KLH3} to identify the binary graph pump with the
three-fermion QCA in $G_3$.

Yu \cite[Corollary~6.18]{Yu} studies a Witt classification in the
complex-linear framework of topological nets. We assume no comparison
between that equivalence relation and adjoint-preserving lattice
circuits.

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Stable classes and the two cuts}\label{sec:setup}

\subsection{Local algebras and the boundary identification}

Give $\Z^d$ the maximum metric. For a function $q:\Z^d\to\Z_{>0}$
the local observable algebra $\mathcal A(q)$ is the union of
$\mathcal A_X(q)=\bigotimes_{x\in X}M_{q(x)}(\mathbb C)$ over finite
sets $X$, using unital inclusions. An isomorphism has spread at most
$r$ if it sends observables in $X$ into observables in the
$r$-neighborhood of $X$. We require a finite spread bound in both
directions. A QCA is such a $*$-automorphism. A circuit layer is a
product of conjugations by unitaries on disjoint sets of uniformly
bounded diameter. A circuit has finitely many layers. These products
act on local observables without the choice of an infinite tensor
product Hilbert space. Families of commuting gates with bounded diameter
and bounded overlap can always be scheduled by a finite coloring.

Stabilization tensors with an identity automorphism. In the
filtered system of site dimensions ordered by pointwise divisibility,
any finite collection of stabilizations has a common refinement
\cite[Definition~2.14 and Corollary~5.4]{JY}. On-site permutations
of tensor factors are circuit layers. Stacking induces
addition on $G_d$, which agrees with composition for automorphisms of
one system. For example a QCA tensored with its inverse is a circuit by
the swap construction below. The identification of this group with the
components of the QCA space is \cite[Theorem~5.10]{JY}. We use
$G_1=\Q_{>0}^{\times}$ by \cite{GNVW}, and $G_2=0$ by
\cite[Theorem~B.5]{ISA} and the boundary identification below. In particular the bound
on the diameter of gates is uniform, while the integers $q(x)$ and
the stabilizing dimensions need not be uniformly bounded.

An invertible subalgebra $\mathcal B\subset\mathcal A(q)$ is a
unital $*$-subalgebra with commutant $\mathcal C$ such that
multiplication identifies $\mathcal B\otimes\mathcal C$ with
$\mathcal A(q)$ with local reconstruction. This means that every
observable supported in $X$ is a finite sum of products $bc$ with
$b\in\mathcal B,c\in\mathcal C$ supported in a fixed enlargement of
$X$. The Brauer group $\Br_n$ uses stable locality-preserving
$*$-isomorphisms of these algebras on $\Z^n$, with possibly different full spin systems
as stabilizations on the two sides. The isomorphism and its inverse
must both have bounded spread. There is no requirement that this
isomorphism itself be a circuit. The inverse is represented by the commutant.

\subsection{Taking and replacing a boundary}

For $d\ge2$ we use, in any coordinate direction, the isomorphism
\begin{equation}\label{eq:boundary}
 \partial:G_d\xrightarrow{\ \sim\ }\Br_{d-1},\qquad
 \partial^{-1}[\mathcal B]=[\operatorname{pump}(\mathcal B)] .
\end{equation}
Here the pump places a copy of $\mathcal B\otimes\mathcal C$ on
each layer, translates $\mathcal B$ one step in the positive normal
direction and fixes $\mathcal C$. The reconstruction bound gives
finite spread for this map and its inverse. We recall the support
arguments because uniformity of the bounds will be used later.

Write the normal coordinate as $z$. For an automorphism $\alpha$
of spread at most $r$ in both directions, the image of the algebra
on $z<0$ contains the algebra on $z<-r$ and is contained in that
on $z<r$. Therefore it is the tensor product of the deep algebra on
$z<-r$ with its intersection $\mathcal B$ with the slab $-r\le z<r$.
Indeed one can extract each matrix coefficient on the finitely many
deep sites of an observable by multiplication with deep matrix units.
The image from $z\ge0$ similarly gives $\mathcal C$. Multiplication
on the slab is injective by pulling both factors back to disjoint
input regions. For surjectivity with support control, pull a slab
observable back, expand it across the input partition, push the two
parts forward and take normalized traces on the two deep regions.
This gives the required sum of products within twice the spread
of the original support. The argument also works between different
input and output matrix systems. For the same systems it gives
the boundary construction of \cite[\S3]{ISA}.

Enlarging the slab adds full matrix systems. Stabilization and
stacking are compatible with this construction. To check the circuit
relation directly, move all gates internal to the two half-spaces
to the input end of a circuit. The remaining gates are crossing
gates conjugated by at most the original depth of internal layers.
They have bounded support in a slab and form a circuit there by
coloring within each original layer. The internal circuit preserves
each half-space algebra. The slab circuit gives a local isomorphism
from the original left slab factor to the new boundary factor and
conversely. Its spread and the slab width are bounded in terms of
depth, diameter and dimension alone. In the stable quotient stacking
agrees with composition, so the construction gives a homomorphism.
Cutting a pump gives back its transported factor up to full matrix
sheets \cite[Theorem~3.4, Lemma~3.6 and Proposition~3.9]{Y}.

For injectivity, Haah's blending theorem
\cite[Lemma~3.14 and Theorem~3.15]{ISA} gives, for a trivial
boundary class, a rule agreeing with $\alpha$ far on one side
and a bilayer shift far on the other, with the appropriate site
systems. Two rules agreeing on a half-space have the same stable
class. Outside the common region tensor each with the missing
site factors of the other and extend the actions by the identity.
The resulting relative automorphism fixes arbitrarily large balls,
so the hole theorem \cite[Theorem~6.1 and Remark~6.2]{KLH2} makes
it a stable circuit. Finally shifts vanish by
\cite[Corollary~6.5]{KLH2}. This proves \eqref{eq:boundary} in the
circuit quotient. See also \cite[\S\S4--5, Remark~5.12]{JY}
and the formulation via Azumaya nets in
\cite[Theorem~3.15 and Remark~3.17]{Lud}.

\begin{lemma}\label{lem:block}
Grouping consecutive sites into blocks of fixed length in any
coordinate and using block indices as the new coordinates preserves
the class in $G_d$ for $d\ge2$.
\end{lemma}
\begin{proof}
First take blocks $[kj,kj+k-1]$ in that coordinate. The cut normal
to it partitions the very same site factors before and after
grouping. Take the slab width a sufficiently large multiple of $k$
in the original system. The slab intersections and their transverse
positions agree exactly. Now use injectivity of \eqref{eq:boundary}.
A change of block origin only reassigns factors a bounded distance.
Such a reassignment is conjugation after stabilization by swaps
between the source registers and a separate copy at the target
positions, with finite coloring of the supports.
\end{proof}

\begin{lemma}\label{lem:period}
Every class in $G_d$, $d\ge2$, has a translation-invariant
representative. Given the two local rules and a spread bound, the
new rule on a cell is determined by finite local data.
\end{lemma}
\begin{proof}
Cut and repump successively along the coordinate axes. A pump is
translation invariant in its normal direction. Every translation
symmetry already gained is tangential to the next cut and preserves
both slab intersections. Thus it is retained. The slab decomposition
by pullback, expansion, forward images and traces gives both local
rules of each new pump without computing any infinite intersection.
Only a bounded neighborhood of each required input is used at a
step. Iterating finitely many times proves the claim. This also
preserves algebraic matrix entries. Compare
\cite[Remark~6.4]{KLH2}.
\end{proof}

\begin{remark}
Allowing unbounded site dimensions in a stabilization is consequential.
For instance, suppose a shift of a $p$-state register at every site
were a circuit after stabilizing to dimensions bounded by $D$. Its
left boundary in a slab would have an extra $p$-state factor per
transverse site. The inverse slab isomorphism above would embed
the boundary over an $L$-box into the original left slab over a
constant enlargement. Canceling the common matrix sizes gives
$p^{L^{d-1}}\le D^{O(L^{d-2})}$, which is impossible.
\end{remark}

\begin{lemma}\label{lem:halfspacecancel}
A QCA of spread $r$ supported in a coordinate half-space becomes a
circuit after sitewise finite stabilization. Depth and gate diameter
can be bounded in terms of $r$ and the lattice dimension alone.
\end{lemma}
\begin{proof}
Restrict the rule to its supporting half-space by commutation with
the exterior. Put copies $\beta_j$ of this restricted rule on
separate registers translated $j$ steps into the half-space,
$j=0,1,\ldots$, using the original registers at $j=0$.
Only finitely many copies meet any given site. First apply in
parallel the pairs $\beta_{2i}\otimes\beta_{2i+1}^{-1}$, then
$\beta_{2i+1}\otimes\beta_{2i+2}^{-1}$, for $i\ge0$. Every added
register has identity action in the product. A pair uses the swap
of corresponding registers one step apart and the conjugate of
that swap by the first rule on its registers. Within either family
the individual gates commute. Bundle all gates of a family with
the same first site into one gate. It has support in the ball of
radius $r+1$ there. A coloring of the centers with separation
greater than $2(r+1)$ gives the asserted bounds.
\end{proof}

\subsection{Strip conjugation and the square class}

An automorphism supported on a strip fixes all observables outside
that strip pointwise. It restricts to the strip by commutation with
the exterior algebra. We group columns into single sites, enlarging
the strip by spectator sites when necessary.

\begin{lemma}\label{lem:strip}
Conjugating a strip automorphism $\gamma$ by any bulk QCA $T$ preserves
its stable class on the strip.
\end{lemma}
\begin{proof}
Adjoin a second copy. For the full on-site swap $S$ the automorphism
\[
 T\otimes T^{-1}=(T\otimes\id)S(T^{-1}\otimes\id)S
\]
is a circuit. The conjugated on-site swaps commute and have uniformly
bounded overlap. Conjugating $\gamma\otimes\id$ by this circuit gives
$(T\gamma T^{-1})\otimes\id$. At each layer all gates disjoint from
the current enlarged strip cancel. The remaining gates form a circuit
on a fixed larger strip, so the conjugation preserves the class there.
\end{proof}

On two copies of a planar spin system let $\tau_{\mathcal B}$ exchange
the two $\mathcal B$ factors and fix the two commutants. It is a QCA
by local reconstruction. A truncation $t$ agrees with $\tau_{\mathcal B}$
sufficiently far above a horizontal line and is the identity sufficiently
far below it. Then $t^2$ is supported on a strip. We take the index of
a rightward shift of a $q$-dimensional matrix site to be $q$ as in
\cite[Theorem~2.2]{Y}. Inverting the index convention preserves its
square class.

\begin{proposition}[Boundary-swap invariant {\cite{Y}}]\label{prop:invariant}
After stabilization a truncation exists. The formula
\[
 I([\alpha])=[\ind(t^2)],\qquad [\mathcal B]=\partial[\alpha],
\]
defines a homomorphism $G_3\to V$.
\end{proposition}
\begin{proof}
We give details to allow nonuniform site dimensions. Since $G_2=0$,
$\tau_{\mathcal B}$ becomes a circuit after adding spectators.
Take two copies of those spectators and compose with their on-site
swap. This is a circuit for the exchange of the enlarged factor.
Truncating a circuit to any half-plane gives the desired bounds.

Two choices differ by a strip QCA, say $t'=t\gamma$.
Lemma~\ref{lem:strip} and multiplicativity of the index imply
$\ind((t')^2)=\ind(t^2)\ind(\gamma)^2$. Tensoring a truncation
with the half-plane exchange of added spins does not affect the
index of its square. Passing to a common stabilization thus removes
both choices. Tensor products give addition in $V$.

For completeness, if a stabilized factor is locally isomorphic to a
full spin system, take the inverse images of its site matrix algebras.
The exchanges of these matrix algebras commute and have bounded
supports near their sites. Exchanging just those in a half-plane
gives an involutive truncation, by local reconstruction and locality
of the isomorphism in both directions. Hence the invariant vanishes
on the zero class. Tensoring with the commutant of a second factor
now proves equality on equivalent representatives, as in
\cite[Remark~4.8 and Theorem~4.12]{Y}.
\end{proof}

\section{A Lagrangian subgroup from a finite collar}\label{sec:collar}

The next theorem deals with the ambiguity in the position of a cut.
A local change of coordinates can move a left half-chain algebra
within a finite collar. We will extract an isotropic subgroup of
maximal order directly from any such intermediate algebra. The
subgroup itself may depend on the collar.

\subsection{Charges on an invariant chain}

Let $G$ be a finite abelian group, written additively. At each
$j\in\Z$ take a copy of $\mathbb C[G]$ with a positive finite
multiplicity, possibly depending on $j$. Write $\mathcal F$ for the
algebraic spin chain on these spaces and $X_g(j)$ for translation by
$g$ on the regular factor. Use the on-site action
$\sigma_g=\prod_j\Ad X_g(j)$ and put
\[
 B=\mathcal F^G,\qquad B(I)=\mathcal F(I)^G,\qquad
 D=G\oplus\widehat G,\qquad q(g,\chi)=\chi(g).
\]
Here $\widehat G$ is the character group with multiplication of
characters. All intervals, including half-lines, carry the union of
their finite-support algebras. The bicharacter of $q$ is
$((g,\chi),(h,\psi))\mapsto\chi(h)\psi(g)$, which is perfect. We call
a subgroup \emph{isotropic} if $q$ is one on it and \emph{Lagrangian}
if in addition it equals its orthogonal complement. For an isotropic
subgroup of a finite nondegenerate metric group the latter condition
is equivalent to having order the square root of the group order.

Use $Z_\chi|h\rangle=\chi(h)^{-1}|h\rangle$ on a regular factor, so
$\sigma_g(Z_\chi)=\chi(g)Z_\chi$. For $x=(g,\chi)\in D$ and $i\in\Z$
set
\begin{equation}\label{eq:collarray}
 \rho_i^x=\left.\Ad\left(Z_\chi(i)\prod_{j\ge i}X_g(j)\right)\right|_B .
\end{equation}
The expression denotes the eventual action of finite products on
each local observable. It preserves $B$ since the implementing words
are homogeneous for $\sigma$. At fixed $i$ these automorphisms form
an action of $D$, since the scalar commutation phases disappear in
conjugation. They act trivially on $B(I)$ when the interval $I$
misses $i$. For $i<k$, the actions at $i$ and $k$ differ by left
composition with conjugation by
$Z_\chi(i)(\prod_{i\le j<k}X_g(j)) Z_\chi(k)^*$, a unitary in
$B([i,k])$.

\begin{theorem}[Finite collar]\label{thm:collar}
Let $P$ be any unital $*$-subalgebra satisfying
\begin{equation}\label{eq:collarsandwich}
 B((-\infty,a])\subseteq P\subseteq B((-\infty,b]),\qquad a<b .
\end{equation}
Then $Z(P)$ is finite dimensional. For $i<a$ every $\rho_i^x$
preserves $P$ and fixes its center pointwise. For each minimal
central projection $p$ of $P$ the subgroup
\begin{equation}\label{eq:collarL}
 L(P,p)=\{x\in D:\rho_i^x|_{pPp}\text{ is inner in }pPp\}
\end{equation}
is independent of $i<a$ and is Lagrangian in $(D,q)$. Here innerness
requires a unitary of the algebraic corner, with unit $p$.
\end{theorem}

\subsection{Extracting the collar algebra}

\begin{proof}[Proof of Theorem~\ref{thm:collar}]
Write $F=\mathcal F((-\infty,a])$ and $E=\mathcal F([a+1,b])$.
Subscripts on these algebras denote character spaces for $\sigma$.
We first show that
\begin{equation}\label{eq:collarC}
 P=(F\otimes C)^G
\end{equation}
for a $G$-invariant unital $*$-subalgebra $C\subseteq E$.

Expand any element of $P$ in matrix units $e_{st}$ on a nonempty
finite left support, using an eigenbasis for the action on the
underlying Hilbert space. Invariance forces the coefficient $c_{st}$
in $E$ to have character inverse to that of $e_{st}$. Multiplying
on the two sides by $e_{ss}$ and $e_{tt}$ in $F^G$ isolates
$e_{st}\otimes c_{st}$ in $P$.

Suppose $c_{st}\in E_\chi$. Adjoin a fresh left site to the finite
left support. In the enlarged left Hilbert space the operator
$e_{st}\otimes 1$ has a nonzero block from every character space
$\lambda$ to $\chi^{-1}\lambda$, since the fresh site contains all
characters. Invariant matrices include the block projections and
all matrices within each block. Left and right multiplication by
them and linear combinations give every linear map between each
such pair of blocks, still with coefficient $c_{st}$. All character
spaces on the enlarged support have equal dimension by regularity.
We may therefore obtain a unitary $u$ of character $\chi^{-1}$ with
$u\otimes c_{st}\in P$. For every $w\in F_{\chi^{-1}}$ the element
$wu^*$ lies in $F^G$, so $w\otimes c_{st}\in P$.

Define
\[
 C_\chi=\{c\in E_\chi:F_{\chi^{-1}}\otimes c\subseteq P\},
 \qquad C=\bigoplus_{\chi\in\widehat G} C_\chi .
\]
The preceding argument recovers every coefficient in $C$. Taking
adjoints preserves the sum. For $c\in C_\chi$, $c'\in C_\psi$ take
left unitaries of the two inverse characters and multiply their
tensors with $c,c'$. The left product is a unitary of character
$(\chi\psi)^{-1}$, so the same multiplication by $F^G$ gives
$cc'\in C_{\chi\psi}$. Thus $C$ is a unital $*$-algebra, and
decomposing invariant tensors into opposite character spaces proves
\eqref{eq:collarC}.

The relative commutant of $F^G$ in $F$ is scalar. Indeed, append a
fresh regular site to the support of an element of that commutant.
It must act by a scalar on each total character block because it
commutes with every matrix in that block. Holding a vector of fixed
character on the original support and varying the fresh character
forces all these scalars to coincide. Consequently a central element
of $P$ is of the form $1\otimes c$ with $c\in C^G$. Commuting with
all tensors of opposite characters now gives $c\in Z(C)$. Hence
\[
                       Z(P)=1\otimes Z(C)^G .
\]
In particular this center is finite dimensional. Identify a minimal
central projection $p$ with the corresponding sum of matrix block
units of $C$ in a single $G$-orbit. Set $C'=pCp$, so that
$pPp=(F\otimes C')^G$.

On $F\otimes C$ the action in \eqref{eq:collarray} is the restriction
of $\Ad U\otimes\sigma_g$, where
$U=Z_\chi(i)\prod_{i\le j\le a}X_g(j)$ has character $\chi$.
It preserves \eqref{eq:collarC} and fixes $Z(P)$ pointwise.
The endpoint-moving unitary above lies in $F^G$ for two starts to
the left of $a$, so compressing it by $p$ proves independence of
the start in \eqref{eq:collarL}.

\medskip
\noindent\textbf{Computing the inner charges.}
Since inner automorphisms form a subgroup, so does their preimage
$L(P,p)$ under the action on the corner. If $w$ implements the action in $pPp$, then $(U^*\otimes p)w$
commutes with $F^G\otimes p$. By the relative commutant calculation,
$w=U\otimes v$ for a unitary $v$ of $C'$. Testing against the
homogeneous tensors of \eqref{eq:collarC} and requiring $w$ to be
invariant gives exactly the conditions
\begin{equation}\label{eq:collarv}
 \Ad v=\sigma_g|_{C'},\qquad
 \sigma_s(v)=\chi(s)^{-1}v\quad(s\in G).
\end{equation}
Conversely these conditions give an implementing unitary.

Choose one matrix block of $C'$ with stabilizer $H\le G$. The blocks
form a transitive $G/H$-set. Inner conjugation fixes the block units,
so $g$ must belong to $H$. On the chosen block implement the action
of $h\in H$ by a unitary $V_h$. These unitaries form a projective
representation since implementers in a matrix algebra are unique up
to phase. Their commutator
$\beta(s,h)1=V_sV_hV_s^*V_h^*$ is scalar since $H$ is abelian.
Commuting through products shows that $\beta$ is a bicharacter, and
$\beta(h,h)=1$.

On the chosen block $v$ must be proportional to $V_g$. Thus
$\chi(s)^{-1}=\beta(s,g)$ for $s\in H$. Conversely, given this
condition put $\chi(r)\sigma_r(V_g)$ on the block indexed by $r+H$,
viewing $V_g$ as supported on the chosen block. Replacing $r$ by
$r+s$ with $s\in H$ multiplies this expression by
$\chi(s)\beta(s,g)=1$. The resulting unitary satisfies both parts of
\eqref{eq:collarv} since translations commute with $\sigma_g$.
We have proved
\begin{equation}\label{eq:collarformula}
 L(P,p)=\{(g,\chi):g\in H,\ \chi|_H=\beta(-,g)^{-1}\}.
\end{equation}
Restriction of characters from $G$ to $H$ is onto. For example,
extend a character one generator at a time by taking an $m$th root
of its value on $mr$ when the coset of the added generator $r$ has
order $m$. There are therefore $|G|/|H|$ choices of $\chi$ for each
$g\in H$. This gives $|L(P,p)|=|G|$, and alternation gives
$\chi(g)=1$ throughout $L(P,p)$. This proves the theorem.
\end{proof}

\subsection{Separating the two chiralities}

\begin{corollary}\label{cor:factor}
Suppose $B=B_+\otimes B_-$ as unital algebraic $*$-algebras, with
$P=P_+\otimes P_-$ for unital $*$-subalgebras $P_\pm\subseteq B_\pm$
and with \eqref{eq:collarsandwich}. Let $\ell$ be a prime and suppose
the $\ell$-primary subgroup of $D$ has an orthogonal decomposition
$D_{(\ell)}=D_+\perp D_-$.
For each $x\in D_\pm$ assume that, for some $i<a$ and a unitary
$u\in P$, the automorphism $\Ad u\circ\rho_i^x$ fixes the opposite
ambient factor pointwise and acts by an automorphism of its own
factor. Then, for every minimal central $p$ of $P$,
\[
 L(P,p)\cap D_{(\ell)}
    =(L(P,p)\cap D_+)\oplus(L(P,p)\cap D_-).
\]
Each intersection on the right is Lagrangian in its summand.
\end{corollary}

\begin{proof}
The center of $P$ is $Z(P_+)\otimes Z(P_-)$, by expanding finite
sums with independent coefficients in one factor and then the other.
Both centers are therefore finite dimensional and $p=p_+\otimes p_-$
for minimal central projections in the respective factors.
The corrected automorphisms preserve $P$ and fix $Z(P)$ pointwise.
If a corrected action is $\alpha_+\otimes\id$, it preserves
$P_+\otimes1=P\cap(B_+\otimes1)$, with equality by applying the
inverse as well. The same holds for the other sign. In particular
these actions restrict to separate automorphisms on the two
corners $p_\pm P_\pm p_\pm$.

For unital $*$-algebras with scalar centers as here, a product of two
$*$-automorphisms is inner on the tensor product exactly when each
is inner on its own factor. Indeed if $w$ implements the product, take
$T=(\id\otimes\lambda)(w)\ne0$ for a linear functional $\lambda$
on the second factor. Then one has $Ta=\alpha_+(a)T$ for
every $a$ in the first factor. Both $T^*T$ and $TT^*$ are scalar, and
the scalar is positive since these algebras embed in $B$. They agree
by associativity, so $T$ rescales to an implementing unitary. Slice
in the other direction for the second factor. The converse follows
by tensoring the unitaries.

For $x_\pm\in D_\pm$, compose their corrected representatives.
On $pPp$ the result differs from $\rho_i^{x_++x_-}$ by an inner
automorphism, since starts may be moved within the left half-line
and all corrections belong to $P$. The slice argument proves the
displayed splitting. Finally every subgroup of a finite abelian group
splits into its primary parts. Theorem~\ref{thm:collar} gives
$|L(P,p)\cap D_{(\ell)}|=\sqrt{|D_{(\ell)}|}$. The two summands
$D_\pm$ are nondegenerate, as distinct primary parts are orthogonal.
Each isotropic intersection has order at most $\sqrt{|D_\pm|}$.
Their product attains the product of these bounds, so both bounds
are equalities.
\end{proof}

A bounded endpoint correction belongs to $P$ for starts far to the
left. Only interval locality is needed, even for a pair of distant
charges.

\section{The invariant chain at a doubled edge}\label{sec:net}

We put a planar Pauli algebra and its commutant on the same side of
a physical cut. Imposing the star constraints of both factors leaves
a one-dimensional invariant algebra. We need two features of this
description. The reconstruction must be uniform in the height of a
bulk observable, and the two sets of strings must be distinguished
even after passage to the quotient.

\subsection{The graph factors}

Use the Pauli convention $ZX=\omega XZ$ on a $p$-dimensional site,
where $\omega=\exp(2\pi i/p)$ and $p$ is prime. Label a word up to
scalar by its shift and clock patterns $(a,b)$, in that order. On
the plane write the finitely supported patterns as columns over
$\F_p[x^{\pm1},y^{\pm1}]$, with positive shifts to the east and
north. The adjoint $\dagger$ transposes and inverts both variables.
The commutator exponent of $(a,b)$ with $(a',b')$ is the constant
coefficient of $b^\dagger a'-a^\dagger b'$. Vanishing of the whole
polynomial tests commutation with every translate.

For a square Laurent matrix $U$ let its graph algebra be the span
of Pauli words $(a,Ua)$. The graphs of $U$ and $U^\dagger$ commute.
If $U-U^\dagger$ is Laurent-invertible they are complementary
invertible factors. Indeed, the decomposition of a label $(a,b)$
has first shift coordinate $(U-U^\dagger)^{-1}(b-U^\dagger a)$
and second coordinate given by the difference from $a$.
This gives a bijection on word bases up to phases and has bounded
range on arbitrary supports.

Use one horizontal and one vertical edge per lattice site, anchored
at their left and lower endpoints respectively, and put
\[
 d=\binom{x^{-1}-1}{y^{-1}-1},\qquad c=\binom{1-y}{x-1}.
\]
The ordinary star $X(d)$ and plaquette $Z(c)$ commute with all
translates of one another since $d^\dagger c=0$.
For $p$ odd and $k\in\F_p^\times$ the first graph is the factor
$\mathcal B_{p,k}$ of \cite[Definition~6.2 and Lemma~6.3]{Y},
with matrix
\begin{equation}\label{eq:graphodd}
 M_k=\frac{k}{2}N,\qquad
 N=\begin{pmatrix}
 y-y^{-1}&(1+x^{-1})y+x^{-1}-1\\
 1-x-(1+x)y^{-1}&x^{-1}-x
 \end{pmatrix}.
\end{equation}
In fact $N^\dagger=-N$, $\det N=4$ and $Nd=2c$.
The second graph is $\mathcal B_{p,-k}$. Write $x_{p,k}$ for the
pump class of the first graph, so $x_{p,-k}=-x_{p,k}$.

At $p=2$ use two species of qubits per edge. Write $\mathcal B_{\rm F}$
for the graph algebra of $T$ and $f$ for its pump class, where
\begin{equation}\label{eq:graphbinary}
\begin{gathered}
 M_0=\begin{pmatrix}y-1&x^{-1}y\\1-x-y^{-1}&x^{-1}-1\end{pmatrix},
 \qquad J=\begin{pmatrix}0&x^{-1}\\-y^{-1}&0\end{pmatrix},\\
 T=\begin{pmatrix}M_0&J\\0&M_0\end{pmatrix},\qquad
 \Omega=T+T^\dagger=\begin{pmatrix}cc^\dagger&J\\J^\dagger&cc^\dagger\end{pmatrix}.
\end{gathered}
\end{equation}
Direct multiplication gives
\[
 M_0d=M_0^\dagger d=c,\quad Jd=(xy)^{-1}c,\quad J^\dagger d=c.
\]
In particular $c^\dagger J^{-1}c=0$. With $R=cc^\dagger$ this
says $RJ^{-1}R=0$. Solving the first row of
$\Omega(u,v)^t=(a,b)^t$ for $v$ leaves coefficient $J^\dagger$
on $u$ in the second row. Thus $\Omega$ is Laurent-invertible.
Both graphs have commutator matrix $\Omega$. Matching the elementary
shift labels, with Hermitian involutive lifts in each case, identifies
the two graph algebras. Indeed, ordered products reduce by the squares
and pairwise commutators and are independent by their distinct shift
labels. The identification is local both ways since on each word its
shift coordinates are read off directly, and a Pauli expansion of an
observable supported in a set uses only labels supported there.
Consequently $2f=0$. The edge calculation below explains the
three-fermion designation of this graph.

\subsection{Reduction by bulk constraints}

Restrict the physical spins to rows $j\ge0$, choose $m\ge2$ and put
$r=m-1$. At each site of row $j\ge m$ impose the graph words whose
shift labels are translates of $d$, separately for each graph
and species. We call these words graph stars. Choose the lifts to
be products of the commuting ordinary stars and plaquettes with the
indicated labels, as detailed below. Let $\mathcal U$ be the group
they generate, and form the algebra
\[
 \mathcal E_m =
 \{O:[O,U]=0\text{ for all } U\in\mathcal U\}
 \big/\langle U-1:U\in\mathcal U\rangle ,
\]
where the commutant is taken among finite-support half-plane
observables and the ideal is taken inside that commutant.
Horizontal localization in an interval means admitting a commutant
representative in its columns, with no bound on vertical extent
other than finiteness. We allow half-infinite intervals.

In a stack use a separate physical system for each complementary pair
of graphs. Write $+$ for the graphs of $M_k,T$ and $-$ for those of
$-M_k,T^\dagger$. In the invariant chain of Section~\ref{sec:collar}
we identify a cyclic charge $(g,b)$ with $(g,\chi_b)$, where
$\chi_b(a)=\omega^{-ba}$, so that $Z^b$ has character $\chi_b$
under the symmetry generated by $X$.

\begin{proposition}\label{prop:net}
For any finite stack, $\mathcal E_m$ is isomorphic to the invariant
chain $\mathcal F^G$ with bounded horizontal spread on intervals
in both directions. Here $G$ has one $\Z/p$ for each odd graph pair
and two $\Z/2$ factors for each binary graph pair. Each site carries
the regular representation with a finite multiplicity. The same
statement holds after tensoring with free matrix chains.

On each odd pair the two graphs realize the charge lines spanned by
$(1,k)$ and $(1,-k)$, respectively. On each binary pair they realize
two orthogonal complementary planes, on each of which every nonzero
element has quadratic value $-1$. More precisely, for every such
charge and any left endpoint $s$, a product of words in the indicated
graph from $s$ to a receding right endpoint acts in the limit by
the standard charge automorphism at $s$ times an inner correction
in a bounded interval about $s$. All words used in these products
commute with the constraints and are supported in rows $j\ge m-2$.
\end{proposition}

We prove the proposition in steps. For the quotient, conjugation by
the constraints acts diagonally on Pauli words. The surviving words
in the commutant have labels orthogonal to the constraints. The group
$\mathcal U$ contains no nonidentity scalar, since it consists of
products of ordinary pure shifts and pure clocks which commute
across the two types. On the labels in the commutant choose one
word per coset of the constraint labels. These words are a free
basis over the central group algebra of $\mathcal U$, since their
products with distinct constraint words have distinct Pauli labels.
Evaluation at the trivial character thus leaves an independent
complex basis indexed by these cosets. In particular a computation
modulo stabilizer labels determines the reduced words up to phase,
and the commutation relations of the representatives descend exactly.
This argument also shows that the quotients of independent copies
tensor together.

\subsection{A dangling row and an odd graph string}

For an odd pair the graph stars have labels $(d,\pm kc)$. The
coefficient change between them and the ordinary stars and plaquettes
is invertible since $2k\ne0$. Hence the resulting constraints are
precisely $X(d)$ and $Z(c)$ at rows $j\ge m$. We first compute
the quotient for these ordinary constraints over any prime field.
All rows below $r$ and the horizontal edges at $r$ are free. The
remaining spins are the vertical edges at $r$ and all edges above.
For a word on these remaining spins, subscript the horizontal and
vertical components by their rows. The commutant conditions are,
for $j\ge m$,
\begin{align}
 a_{h,j}-a_{h,j+1}+(x^{-1}-1)a_{v,j}&=0,\label{eq:neta}\\
 (x-1)b_{h,j}+b_{v,j-1}-b_{v,j}&=0.\label{eq:netb}
\end{align}
Use star and plaquette coefficients
\[
 u_j=-\sum_{t\ge j}a_{v,t},\qquad
 w_j=-\sum_{t> j}b_{h,t}\quad (j\ge m)
\]
and set them to zero below $m$. Subtracting $du$ from $a$ kills
the vertical entries above $r$, since $u_{j+1}-u_j=a_{v,j}$
there. Equation~\eqref{eq:neta} and finiteness then kill the
horizontal entries at $j\ge m$. Subtracting $cw$ from $b$ kills
all horizontal entries above $m$, since $w_j-w_{j-1}=b_{h,j}$
there. Reading \eqref{eq:netb} down from infinity leaves only
$b'_{h,m}=\sum_{t\ge m}b_{h,t}$ and $b'_{v,r}=(1-x)b'_{h,m}$.
The two difference equations have unique solutions with the stated
boundary conditions. In particular no nonzero reduced pattern can
be a constraint pattern.

Write $h(i,j),v(i,j)$ for the two edges at $(i,j)$. We have obtained
generators and an identification with an invariant cyclic chain
\begin{equation}\label{eq:netedge}
 \begin{aligned}
 D_i&=X_{v(i,r)} &&\longmapsto X_i,\\
 T_i&=Z_{h(i,m)}Z_{v(i,r)}Z_{v(i+1,r)}^{-1}
      &&\longmapsto Z_i Z_{i+1}^{-1}.
 \end{aligned}
\end{equation}
The associated power and commutator relations agree term by term.
The invariant labels have arbitrary shift coordinates and total
clock exponent zero. The clock pattern is uniquely a finite sum of
the displayed differences, by partial summation. This proves
bijectivity. Vertical sums preserve horizontal intervals, and
differences increase them by at most one site. In the inverse
direction the partial sums of a neutral pattern supported in an
interval use only bonds inside it. This is the reason we work with
intervals. The lift of two separated charged endpoints can involve
the whole interval between them.

For an odd pair put $e_v=(0,1)^t$. The graph words $W_i^\pm$ with
shift label $x^iy^r e_v$ give, up to phase,
\begin{equation}\label{eq:netoddword}
 W_i^\pm\ \sim\
 D_i (T_{i-1}T_i)^{\pm k/2}
 \left(Z_{h(i-1,r)}Z_{h(i,r)}^{-1}\right)^{\pm k/2}.
\end{equation}
Indeed the second column of $N$ contributes horizontal coefficients
$1+x^{-1}$ at $m$ and $x^{-1}-1$ at $r$ after removing $x^i$,
and vertical coefficient $(1-x)(1+x^{-1})$ at $r$. These give
exactly the indicated labels, proving commutation with the
constraints as well. For $s\le i<t$ multiply the words in increasing
order. In the chain coordinates the result, up to a scalar, is
\[
 \left(\prod_{i=s}^{t-1}X_i\right)
 (Z_{s-1}Z_s Z_{t-1}^{-1}Z_t^{-1})^{\pm k/2}
 (Z_{h(s-1,r)}Z_{h(t-1,r)}^{-1})^{\pm k/2}.
\]
The last factor acts on the free spins. At the left end one may
replace $(Z_{s-1}Z_s)^{\pm k/2}$ by $Z_s^{\pm k}$ at the cost of
a neutral bond supported on $[s-1,s]$. The free left-end operator
also belongs to the invariant algebra. The right-end terms commute
with each fixed local observable once $t$ is sufficiently large.
Thus on the invariant algebra the limiting adjoint action is that
of the ray of $X$'s with the single left charge $Z_s^{\pm k}$,
up to an inner correction at the left. While the ray description
uses the ambient spin chain, the correction is invariant on its own.

\subsection{Two binary species and the offset of the plaquettes}

For the graphs of \eqref{eq:graphbinary} the clock columns of the
graph stars, with the common translate omitted, are
\[
\begin{array}{c|cc}
\text{shift}& T&T^\dagger\\ \hline
(d,0)^t &(c,0)^t&(c,c)^t\\
(0,d)^t &((xy)^{-1}c,c)^t&(0,c)^t .
\end{array}
\]
Adding across the two graphs gives the second species' plaquettes
at rows $j\ge m$ and the first species' plaquettes at $j\ge r$.
Removing those plaquettes from the listed words gives the ordinary
stars of both species at rows $j\ge m$. These operations hold for
the chosen lifts because all ordinary stars and plaquettes commute
and square to one.

The second species gives \eqref{eq:netedge} at $p=2$.
For the first species the horizontal edges at $r$ are now involved
in \eqref{eq:neta}, which also holds at $j=r$. With the same
star reduction the only residual shift coordinates are $a'_{v,r}$
and $a'_{h,r}=(1+x^{-1})a'_{v,r}$. Start the plaquette reduction
one row lower, setting $w_j=-\sum_{t>j}b_{h,t}$ for $j\ge r$.
All horizontal clock entries above $r$ disappear, and
\eqref{eq:netb} then kills every vertical clock entry at or above
$r$. As before the differences determine the constraint coefficients
uniquely. Thus on the first species we have the identification
\[
 E_i=X_{v(i,r)}X_{h(i,r)}X_{h(i-1,r)}
      \longmapsto Z_{i-1}Z_i,\qquad
 H_i=Z_{h(i,r)}\longmapsto X_i .
\]
Here we have included the Fourier change of basis so both chains
have symmetry generated by $X$. Adjacent differences again give
the interval support bounds in both directions.

Consider the four graph words with shift labels
\[
 u=\binom{e_v y^{r-1}+dy^r}{0},\qquad
 v=\binom{0}{e_v y^r}.
\]
The upper component of $u$ is $y^r(1+x^{-1},1)^t$, the shift
pattern of $E_0$. In the following table $Z_\ell(b)$ denotes a clock
pattern on the free spins of species $\ell$. The index $-1$ is a
column index. The reduced words are given up to phases.
\begin{equation}\label{eq:nettable}
\begin{array}{c|c|c}
 \text{graph label}&\text{two chain factors}&\text{free spins}\\ \hline
 (u,Tu)&E_0H_{-1}&Z_1(y^{r-1}(0,1+x^{-1})^t)\\
 (v,Tv)&H_{-1}D_0T_{-1}&1\\
 (u,T^\dagger u)&E_0H_0T_0&Z_1(y^{r-1}(1+x^{-1},1+x)^t)\\
 (v,T^\dagger v)&D_0T_0&Z_2(y^r(1+x^{-1},0)^t)
\end{array}
\end{equation}
For verification the first species in rows one and three contains
the imposed plaquette $cy^r$. Removing it leaves $M_0 e_v y^{r-1}$
and $M_0^\dagger e_v y^{r-1}$, respectively, where
\[
 M_0 e_v=\binom{x^{-1}y}{1+x^{-1}},\qquad
 M_0^\dagger e_v=\binom{1+x^{-1}+y}{1+x}.
\]
The second species in row three has
$J^\dagger e_v y^{r-1}+cy^r=y^r(y,1+x)^t$, the clock pattern
of $T_0$. In row two the first species gives $Je_v y^r=x^{-1}y^r(1,0)^t$.
The two second-species columns in rows two and four follow from
the displayed $M_0,M_0^\dagger$ columns multiplied by $y^r$.
This also verifies that every listed word commutes with the constraints.

Take products of horizontal translates from $s$ through $t-1$.
Each polynomial $1+x^{\pm1}$ on the free spins telescopes to the
two ends. A running product of $E_i$ or $T_i$ leaves one $Z$
at each end on its chain. A running product of $H_i$ or $D_i$
gives the corresponding symmetry string. Shifting a string by one
site changes it by invariant endpoint $X$'s, and moving a $Z$ by
one site costs a neutral bond. In coordinates $(g_1,b_1,g_2,b_2)$
the respective charges in the four rows are
\begin{equation}\label{eq:netcharges}
 (1,1,0,0),\qquad (1,0,1,1),\qquad
 (1,1,0,1),\qquad (0,0,1,1).
\end{equation}
For $q=(-1)^{g_1b_1+g_2b_2}$ the first two and last two span
orthogonal planes. The vectors in each pair and their sum all have
value $-1$. In particular the planes are nondegenerate and complementary.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:net}]
The products just constructed give the standard ray actions up to
invariant endpoint corrections. Multiplying such products in a
fixed order, or taking powers, adds the labels because reordering
Paulis changes only a scalar. This gives all elements in the indicated
subspaces with the same bounded endpoint control. For independent
copies the product of fixed algebras is the fixed algebra under the
product group, as one sees by averaging separately on each component.
The tensor product of the cyclic regular representations is regular
for this product. All free spins in the finitely many unconstrained
rows give finite site multiplicities, as does any additional free
matrix chain. This proves the asserted interval bounds and the
description of the charge actions.
\end{proof}

\section{An obstruction to stable tensor decomposition}\label{sec:obstruction}

We now compare two descriptions of one constrained algebra.
A trivialization of a proposed relation need not respect a chosen
cut. The purpose of the finite collar is to allow precisely this
freedom.

For each odd prime let $Q_p$ be a nonsingular symmetric form over
$\F_p$, given in a diagonal basis with entries $k_{p,i}$. Allow
the zero-dimensional form and assume that only finitely many
dimensions $n_p$ are nonzero. Set $x_p(Q_p)=\sum_i x_{p,k_{p,i}}$.
Call a form metabolic if it has a totally isotropic subspace of half
its dimension.

\begin{theorem}\label{thm:obs}
For $\epsilon\in\{0,1\}$ one has
\[
 \epsilon f+\sum_{p>2} x_p(Q_p)=0\ \text{ in }G_3
 \quad\Longleftrightarrow\quad
 \epsilon=0\ \text{ and every }Q_p\text{ is metabolic}.
\]
In particular $f$ has order two and the odd-prime graph maps
induce a joint injection $\bigoplus_{p>2}W(\F_p)\hookrightarrow G_3$
with image disjoint from $\langle f\rangle$.
\end{theorem}

\subsection{Relations coming from congruences}

The commutator matrices for the first graphs at $p$ combine to
$-Q_p\otimes N$ in the convention of Section~\ref{sec:net}.
A congruence on the species labels is realized by the corresponding
products of generators on each edge. Choose lifts of order $p$.
The commutators and power relations present the algebra because
distinct ordered monomials have distinct shift labels. The species
matrix is invertible, giving a local inverse, and the support
assertion on arbitrary sets follows by Pauli expansion. Thus
$x_p(Q_p)$ is independent of the diagonalization. A hyperbolic
pair $\langle k,-k\rangle$ is the product of the two complementary
graphs in \eqref{eq:graphodd}. Each metabolic form in odd
characteristic is a sum of such pairs, by choosing a basis of
a Lagrangian and subtracting half the Gram matrix of a dual
basis to make the latter isotropic. This proves sufficiency
and the factorization through the Witt group.

\subsection{Pulling a cut back through a trivialization}

Assume the left-hand relation of Theorem~\ref{thm:obs}. Use one
complementary pair of physical graphs for each diagonal entry,
including one binary pair if $\epsilon=1$. Denote their product
spin plane by $\mathcal M$ and the two products of graph factors
by $\mathcal A_\pm$. The relation and \eqref{eq:boundary} make
$\mathcal A_+$ Brauer trivial. Since $\mathcal A_-$ represents
its inverse, there are matrix systems $E_\pm,F_\pm$ and local
$*$-isomorphisms
\[
       \phi_\pm:\mathcal A_\pm\otimes E_\pm\longrightarrow F_\pm
\]
with local inverses. Here and below a matrix system in an algebra
formula denotes its local algebra. Compose their tensor product
with inverse multiplication in the physical plane to get
\[
 \phi:\mathcal M\otimes E_+\otimes E_-
         \longrightarrow F_+\otimes F_- .
\]
Choose a common integer spread bound $r\ge1$ in both directions.
Let $R$ be the inverse image of the upper half-plane $y\ge0$
in the target. It contains every site algebra at $y\ge r$ and
is supported in $y\ge-r$. By the slab calculation of
Section~\ref{sec:setup},
\[
 R=(\mathcal M\otimes E_+\otimes E_-)|_{y\ge r}\ \otimes D_0 ,
\]
where $D_0$ is an invertible factor in $-r\le y<r$, regarded
as a line of columns. Since $\Br_1=0$ \cite[Theorem~B.5]{ISA},
$D_0$ becomes an ordinary matrix chain upon adjoining a matrix
chain. Concretely, tensor $R$ and its image with the same
additional chain, putting this unconstrained chain in the plus
target at $y=0$. We may thus use matrix coordinates for the strip
with bounded horizontal spread in both directions. We do not
require these coordinates to respect either chirality.

Choose $m>r+4$. Inside $R$ impose all the graph stars of
Section~\ref{sec:net} at rows $y\ge m$ with their specified lifts.
Also fix each spectator site of $E_\pm$ at $y\ge m$ by a diagonal
unitary with a simple eigenvalue $1$ and all other eigenvalues
different from $1$. The additional chain at the cut is left free.
These constraints commute and each belongs to just one of the two
stabilized graph factors. Take their common centralizer in $R$
and divide by the ideal there generated by each constraint minus
the identity. Call this quotient $B$.

In the original physical coordinates, the spectator constraints
leave just scalars on the fixed sites. This follows by taking the
indicated matrix corner at finitely many sites at a time.
Their other rows and the strip supply free matrix chains.
Apply Proposition~\ref{prop:net} to the upper plane starting at
row $r$, translating the origin of the row coordinates. This
identifies $B$ with $\mathcal F^G$ of Section~\ref{sec:collar}
with uniform horizontal interval bounds. In particular it supplies
a nonzero faithful algebraic realization of the quotient.

In the target coordinates $R$ is a product of the two upper
half-planes, with the extra chain assigned as above. The constraints
from opposite signs act separately. Thus, denoting the corresponding
centralizer quotients by $B_\pm$, we have
\[
                              B=B_+\otimes B_-.
\]
Indeed a finite tensor sum commuting with the first list, expanded
with independent second coefficients, has each first coefficient
in the corresponding centralizer. Repeat on the other side. The
ideal in the result is the sum of the two ideals tensored with
the opposite centralizer, and quotienting gives the asserted
algebraic tensor product. The nonzero tensor factors are realized
inside $B$ by their unital inclusions.

\subsection{The half-chain and its charge actions}

In $B_\pm$ take the subalgebra $P_\pm$ of classes admitting
centralizer representatives in columns $x\le0$ of the respective
target half-plane. In the invariant-chain description the product
$P=P_+\otimes P_-$ satisfies, for some fixed $w>0$,
\begin{equation}\label{eq:wedgesandwich}
           B((-\infty,-w])\subseteq P\subseteq B((-\infty,w]).
\end{equation}
For the second inclusion pull back representatives by $\phi^{-1}$
and use the horizontal support bound of the quotient calculation.
For the first, lift an invariant word on the far left to a centralizer
representative using the inverse interval bound. The forward map
$\phi$ puts it in $x\le0$ for sufficiently large $w$. Expanding there
with independent coefficients as above keeps both sets of coefficients
in those columns and in the respective centralizers. These estimates
are independent of the vertical extent of the starting observable.
This is where interval control of the lifted observable is sufficient.

Fix a primary component. For any of its graph charges take the
strings of Proposition~\ref{prop:net} starting in a sufficiently
negative column $i$. Each finite word is in $R$, commutes with
all constraints and belongs to a single stabilized graph factor.
Its image in the quotient consequently belongs to the corresponding
$B_\pm$. Its adjoint action on each element of $B$ stabilizes as
the other endpoint recedes to $+\infty$, because in the invariant
chain it is a symmetry string with bounded endpoint corrections.
The same is true of the inverse. Thus the limiting action is an
automorphism fixing the opposite factor pointwise and preserving
its own factor in both directions. By \eqref{eq:wedgesandwich}
the left correction is a unitary in $P$. The remote correction
drops out. These are exactly the hypotheses of Corollary~\ref{cor:factor}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:obs}]
Choose any minimal central corner of $P$. At the odd prime $p$
the two charge subspaces inside $\F_p^{n_p}\oplus\F_p^{n_p}$
are
\[
 D_\pm=\{(a,\pm Q_p a):a\in\F_p^{n_p}\},\qquad
 q(a,b)=\exp(-2\pi i a^t b/p).
\]
They are orthogonal for the polar bicharacter. Invertibility of
$2Q_p$ makes them complementary. By Corollary~\ref{cor:factor}
each has a Lagrangian, so $Q_p$ is metabolic. This applies to
each prime separately even in the presence of the binary pair.

If $\epsilon=1$, apply the same corollary at the prime two.
Each of the planes in \eqref{eq:netcharges} would contain an
isotropic line, whereas every nonzero element has quadratic
value $-1$. Thus $\epsilon=0$. Since $2f=0$, this proves all
the claims.
\end{proof}

\begin{example}\label{ex:three}
For $p=3$, two copies of $x_{3,1}$ would require an isotropic
line for $a^2+b^2$ over $\F_3$. The only squares are $0,1$, so
this double is nonzero. In contrast $\langle 1,-1\rangle$ has
isotropic line spanned by $(1,1)$ and cancels by complementary
graphs. The obstruction distinguishes these two stacks although
both have trivial square class.
\end{example}

\section{The two planar hopping algebras}\label{sec:hops}

We record the microscopic data used from \cite{S} and derive a
presentation that works on both the plane and large periodic lattices.
The finite version will allow us to change matrix coordinates on
entire spectral sectors without using an infinite product of spectral
projections.

\subsection{Edges, stars and phases}

Index every primal face by its lower left corner $r\in\Z^2$.
Write $h_r,v_r$ for the horizontal and vertical edges leaving $r$
in the positive directions. A dual vertex is a primal face, and a
dual edge carries the label of the primal edge it crosses. Around
the dual square of upper right vertex $r$ put
\[
 L=h_{r-\hat x},\qquad R=h_r,\qquad B=v_{r-\hat y},\qquad T=v_r.
\]
The ordered signed star of an edge family $b$ is
$S_r(b)=b_L b_R^{-1} b_B b_T^{-1}$. We use $a_e,g_r$ for the
physical semion hoppings and face loops, and $A_e,G_r$ for their
level-four counterparts. Put $\zeta=\exp(\pi i/4)$.
For $e$ joining dual vertices $j,k$ the relations include
\begin{align}
 &g_r^2=1,\quad S_r(a)=i g_r,\quad a_e^2=g_jg_k,\quad
       a_eg_ra_e^{-1}=(-1)^{\mathbf1_{\{j,k\}}(r)}g_r,
       \label{eq:loops}\\
 &G_r^4=1,\quad S_r(A)=\zeta G_r,\quad A_e^4=G_j^2G_k^2,\quad
       A_eG_r A_e^{-1}=i^{-c_{er}}G_r .
       \label{eq:level}
\end{align}
The loops in either family commute. The signed incidence $c$ is
specified below. Each family has a commuting complementary family,
written with bars. In the semion case the barred scalar commutators
are conjugated and $S_r(\bar a)=-i\bar g_r$.

Use $x,y$ for positive translations of patterns and $\dagger$ for
transpose followed by inversion of both variables. The integer
Laurent matrices, with horizontal edges first, are
\begin{equation}\label{eq:data}
\begin{gathered}
 M=\begin{pmatrix}y-1&x^{-1}y\\1-x-y^{-1}&x^{-1}-1\end{pmatrix},
 \quad K=M-M^\dagger,\quad p=(1+y^{-1},\,1+x^{-1}),\\
 d_{\Z}=\binom{x^{-1}-1}{y^{-1}-1},\quad
 c=Md_{\Z}=\binom{1-y}{x-1},\qquad Kd_{\Z}=2c .
\end{gathered}
\end{equation}
Here $p$ sends an edge to the sum of its incident faces and $d_{\Z}$
gives the exponents of a signed star. For edge indices $e,e'$,
$K_{e,e'}$ denotes an entry of the ordinary integer matrix acting
on all edge coordinates, with the same convention for $c_{er}$.
The multiplicative commutators are
\begin{equation}\label{eq:comm}
 [a_e,a_{e'}]=i^{-K_{e,e'}},\qquad
 [A_e,A_{e'}]=\zeta^{-K_{e,e'}} .
\end{equation}

These are the reduced operators of
\cite[Eqs.~(5), (11), (12), (45), (72), (121)--(124)]{S} and
\cite[Appendix~G, Eqs.~(298), (301), (304)--(306), (311), (324)--(328)]{S}.
For example the parent clock decoration on a unit edge vector
$\mathbf e_e$ is $M\mathbf e_e$. With $ZX=\xi XZ$, commuting a shift
times this decoration through another such word gives exponent
$M_{e',e}-M_{e,e'}$ in powers of $\xi$. The scalar survives
reduction, giving \eqref{eq:comm} for $\xi=i,\zeta$. We use
the bounded reconstruction of the physical spin algebra from both
chiralities \cite[Proposition~1 and Appendix~G.4]{S}. All of these
identities involve fixed finite neighborhoods and thus also hold
after periodizing the physical operators on sufficiently large tori.

\begin{lemma}\label{lem:labels}
Let $E$ be the group of finitely supported integer edge patterns on
the plane, or of all integer edge patterns on a sufficiently large
square torus. Put
\[
 L_0=2I+d_{\Z}p,\qquad J=\begin{pmatrix}0&x^{-1}\\-y^{-1}&0\end{pmatrix}.
\]
Then the groups of hopping monomials modulo scalar phases for the
two unbarred families are, respectively,
\[
                    E/L_0E,\qquad E/2L_0E .
\]
For either family the commutators and the star and power relations
above determine all word identities, including their scalars. Distinct
labels give linearly independent monomials. For every integer $n$,
\begin{equation}\label{eq:powers}
 S_r(a^n)=i^{n^2}g_r^n,\qquad S_r(A^n)=\zeta^{n^2}G_r^n .
\end{equation}
An operator of either factor supported in a finite set $X$ is a
linear combination of its words in a fixed neighborhood of $X$.
The bound is independent of the set and the period.
\end{lemma}

\begin{proof}
Multiplication over the integer Laurent ring gives
\begin{equation}\label{eq:KL}
 KL_0=4J,\qquad L_0^\dagger K=-4J^\dagger,\qquad \det K=4 .
\end{equation}
In particular $K$ is injective on $E$ even after periodization,
by its adjugate and the absence of integer torsion in $E$.
For $m=1,2$ a word of pattern $t$ commutes with the whole family
exactly when $Kt\in 4m E$. Since $J$ is a signed permutation, the
first identity and injectivity give $t\in mL_0E$. Conversely the
column of $L_0$ at $e$ is the pattern of $a_e^2g_jg_k=1$, after
expressing loops through stars. The column of $2L_0$ corresponds
to $A_e^4G_j^2G_k^2=1$. Thus every central word is scalar and its
value follows by subtracting these columns with the prescribed
phases, reordering by the commutation relations. This argument
also detects any potential winding relation on a torus. Distinct
labels have distinct conjugation characters, hence are linearly
independent by simultaneous eigenspace decomposition on any finite
span of words.

For the four signed factors in order $L,R,B,T$, the commutator
exponents for the six pairs in lexicographic order, read from $-K$
with the two inverse signs, are $0,-1,1,1,1,0$. Their sum is $2$.
Thus raising the ordered star to the $n$th power gives the star of
the $n$th powers times $\xi^{-2\binom n2}$. This proves
\eqref{eq:powers}, including negative $n$.

Finally expand each microscopic site matrix using the bounded
reconstruction by the two families. Multiply these expansions over
$X$ and collect barred terms on the right. The multiplication map
from the two factors is injective, for distinct pairs of labels
have distinct characters under the two commuting families
(the barred calculation uses the opposite pairing). Applying the
identity on the desired factor and the normalized trace on the other
therefore extracts a word expansion of any element of the former.
No filling of holes in $X$ is needed.
\end{proof}

\subsection{The loop commutant on the plane}
For the remainder of this section we work only with semion factors
on the infinite plane. The following result is used for observables
of bounded diameter.
\begin{lemma}[Loop algebra]\label{lem:mas}
The finite products of loop involutions from the two families have
no relations except their orders and commutativity. The local operators
commuting with every loop are precisely local functions of the loops.
Both assertions persist on taking independent copies.
\end{lemma}
\begin{proof}
A path of hoppings from one vertex to a remote vertex flips just the
two endpoint loops of that family. Hence every assignment of eigenvalues
on any finite list occurs. A hopping word commuting with every loop
has an even edge pattern at each dual vertex in each family. Modulo
two, each such finite cycle is a sum of boundaries of squares.
Using \eqref{eq:loops} to remove them and reduce
even powers leaves a loop product up to a scalar. All steps can be made
in an enclosing rectangle. For a linear combination, average over
conjugations by the finitely many loops meeting the words to keep
only the words with no endpoints. This proves the commutant assertion
with a uniform support bound for input disks of bounded radius.
This argument uses finite fillings in the plane. We use the
presentation of Lemma~\ref{lem:labels} for periodic lattices.
\end{proof}

\section{A circuit for the semion exchange}\label{sec:drive}

We first construct a circuit for the full planar swap. Its particular
decomposition will allow us to read off the transport left by a cut.
The first part moves endpoints of hopping strings. The second part
integrates the residual phases by local diagonal gates.

\subsection{A circuit on two copies}
Use primes for the second copy. Let $\tau$ swap the unbarred factors
and fix the barred ones. Write
\[
 z_p=g_pg'_p,\quad S(z)=i^{(1-z)/2},\quad b_e=a_e(a'_e)^{-1}.
\]
Orient vertical dual edges upward and horizontal dual edges to the left.
For this orientation $p\to q$ put
\[
                  D_e=b_e S(z_p)S(z_q)^{-1}.
\]
The $D_e$ are Hermitian involutions commuting with every $z$. Indeed,
$b_e^2=z_pz_q$. Two $D$'s anticommute exactly when the edges share
one endpoint. The commutator of two $b$'s is the square of the
single-copy commutator, which by \eqref{eq:loops} is the sign counting
common endpoints. Each $g_p$ anticommutes with just the incident $D_e$.
In addition,
\begin{equation}\label{eq:flux}
                  D_LD_RD_BD_T=-z_r .
\end{equation}
Indeed the signed product $b_L b_R^{-1} b_B b_T^{-1}$ is
$(i g_r)(i g'_r)=-z_r$ by \eqref{eq:powers} at $1$ and $-1$.
Removing the two inverses multiplies by $z$ at the upper left and
lower right corners. These two signs occur once more from the four
$S$ corrections and cancel.
Consequently two finite $D$-paths with the same endpoints differ by
a scalar and a product of $z$'s. Indeed their sum modulo two is a
finite cycle, and removing each elementary square uses only the
displayed flux relation and scalar commutators. For paths of bounded length this is local.

Let $A$ be the vertices of even coordinate sum. In four successive
rounds match each $v\in A$ with its neighbor to the right, up, left,
and down, respectively. On each matched edge use the gate
$\exp(i\pi D_e/4)$. The gates of a round commute and can be split
into boundedly many disjoint layers. Follow conjugation in the stated order.
If an operator $O$ anticommutes with $D_e$ the gate sends it to $iD_eO$.
A product $D_{\gamma}g_v$ for a path from $v$ to $w$ anticommutes
precisely with the $D$'s incident to $w$. This proves by induction that
the matching path tracks $g_v$. A $D$-path without $g_v$ has two
moving endpoints, with two coincident endpoints canceling modulo two.

\begin{center}
\begin{tikzpicture}[x=.86cm,y=.86cm,>=Stealth,thick,font=\small]
\foreach \s in {0,6.7}{
 \begin{scope}[shift={(\s,0)}]
 \foreach \j in {0,1,2}{
 \draw[gray!40,thin] (0,\j)--(4,\j);}
 \foreach \j in {0,1,2,3,4}{
 \draw[gray!40,thin] (\j,0)--(\j,2);}
 \foreach \i in {0,...,4}\foreach \j in {0,...,2}{
 \pgfmathtruncatemacro{\parbit}{mod(\i+\j,2)}
 \ifnum\parbit=0 \fill[ink] (\i,\j) circle (2.1pt);
 \else \draw[ink,fill=white] (\i,\j) circle (1.8pt);\fi}
 \end{scope}
}
\foreach \x/\y/\xx/\yy/\n/\pos in {1/1/2/1/1/above,2/1/2/0/2/right,2/0/1/0/3/below,1/0/1/1/4/left}
 \draw[sea,->,shorten >=3pt,shorten <=2pt] (\x,\y)--(\xx,\yy) node[midway,\pos]{\scriptsize\n};
\node[ink,above] at (2,2.13) {\sffamily\small Closed path in the bulk};
\node[ink,above] at (8.7,2.13) {\sffamily\small Successive boundary cycles};
\foreach \x in {6.7,7.7,8.7,9.7}
 \draw[rust,->,shorten >=3pt,shorten <=2pt] (\x,0)--++(1,0);
\foreach \x/\t in {6.7/v,8.7/{v+2\hat x},10.7/{v+4\hat x}}
 \node[below] at (\x,-.05) {\scriptsize$\t$};
\draw[rust,dashed,thin] (6.4,-.62)--(11,-.62);
\end{tikzpicture}\\[4pt]
\parbox{.9\linewidth}{\footnotesize\textbf{Figure 1.}
Filled sites have even parity. In the full plane the four matchings
take a marked endpoint around one square. Above a horizontal cut
the second and fourth partners of an even boundary endpoint are
missing, so it moves two steps right per cycle.}
\end{center}

In the plane every path starting at $v$ returns to $v$ around a square.
Its upper right corner is $\pi(v)=v+\hat x$ for $v\in A$ and
$\pi(v)=v+\hat y$ otherwise. This is a bounded-displacement bijection
because the two parity classes translate onto opposite parity classes.
For an even starting vertex the traversed edges are $T,R,B,L$,
and for an odd vertex they are $B,L,T,R$. The four factors of $i$
multiply to one and the operators multiply in reverse order.
The words $D_LD_BD_RD_T$ and $D_RD_TD_LD_B$ both differ from
$D_LD_RD_BD_T$ by a minus sign, by counting the transpositions of
incident edges. Thus \eqref{eq:flux} gives the exact action
\[
                       g_v\longmapsto z_{\pi(v)}g_v .
\]
For each $v$ apply $D$ on $\{v,\pi(v)\}$ controlled on
$z_{\pi(v)}=-1$. This multiplies the image at $v$ by $z_{\pi(v)}z_v$,
since $v$ also ends the edge from $\pi^{-1}(v)$. These gates have
bounded overlap. Order them by a fixed finite coloring. Their action
on $g_v$ is independent of this order because they fix $z$.

Call the resulting circuit $U$, using the same symbol for its adjoint
action. Then $U(g_v)=z_v g_v=g'_v$ and $U(g'_v)=g_v$.
Both $U$ and $\tau$ fix all $z$, all barred hoppings, and each
$a_e a'_e$. The last assertion follows since this product commutes
with every $D$ and $z$. For an edge $e=pq$, the operator $D_e g_p g_q$
also commutes with every $D$ and $z$, and is fixed by $\tau$ since
$\tau(D_e)=z_pz_qD_e$. Hence $U$ and $\tau$ agree on $D_e$ as well.

Set $\delta=\tau U^{-1}$. It fixes $g,g',D$ and the barred factors.
The operator $a_e^{-1}\delta(a_e)$ commutes with all loops, so is
a local function of them by Lemma~\ref{lem:mas}. It commutes with all
barred hoppings and all $D_d$, because conjugating $D_d$ by $a_e$
gives a scalar times $D_d$ times a function of $z$, fixed by $\delta$.
It therefore depends only on $z$. Indeed, paths to distant endpoints can flip
each barred bit separately on a finite region and flip both unbarred
bits together at any chosen vertex. Since $\delta$ fixes $b_e$,
the same phase occurs in the two copies. More explicitly, writing $\delta(a_e)=a_e f_e$ and
$\delta(a'_e)=a'_e f'_e$, the identity
$a_e f_e(f'_e)^{-1}(a'_e)^{-1}=b_e$ gives $f_e=f'_e$.
\subsection{Integrating the phases}

\begin{lemma}\label{lem:phase}
Suppose that $\delta$ fixes $g_v,g'_v,\bar a_e,\bar a'_e$ and acts by
\[
  \delta(a_e)=a_e f_e(z),\qquad
  \delta(a'_e)=a'_e f_e(z),\qquad z_v=g_vg'_v,
\]
where the phases $f_e$ depend only on the $z$'s within a uniformly
bounded distance of $e$. Then $\delta$ is a finite-depth circuit of
commuting gates, each a function of the $z$'s in a bounded region.
\end{lemma}
\begin{proof}
Write $t_v\in\{0,1\}$ for the bit with $z_v=(-1)^{t_v}$, and $t^A$
for the configuration obtained by flipping the bits in $A$. We abbreviate
$t^{\{x,y\}}$ to $t^{xy}$. Independence of the loops lets us test
identities of local functions on arbitrary bit configurations.

For distinct vertices $x,y$ take a product $P$ of unprimed hoppings
along a path between them. It flips precisely $t_x,t_y$ and satisfies
$\delta(P)=P F_{xy}(t)$. To check independence of the path product, take another choice $Q$. Then $PQ^{-1}$ has no endpoints, hence is a
scalar times a product of loops and is fixed by $\delta$. In particular
$F_{xy}=F_{yx}$. Taking products of paths gives
\[
 F_{xy}(t^{xy})F_{xy}(t)=1,\qquad
 F_{xy}(t^{yw})F_{yw}(t)=F_{xw}(t)
\]
for distinct $x,y,w$. There is a fixed $R$ such that $F_{xy}$ depends
only on the square neighborhoods $B_R(x)\cup B_R(y)$. Indeed the phase
is supported in a fixed-width neighborhood of any chosen path. For each
site outside the two squares one can route the path outside the square
of that width about the site, since its complement in the plane lattice
is connected.

Call a pair distant if its distance in the maximum norm exceeds $2R$.
For a distant pair let $u,v$ be the bits in the two disjoint squares.
For $w$ distant from both endpoints the second identity gives
\[
 \frac{F_{xy}(u,v)}{F_{xy}(0,v)}
   =\frac{F_{xw}(u,0)}{F_{xw}(0,0)}.
\]
Here we used input bits $v^y$ at the second square and zero at the third.
Choosing a common $w$ for any two choices of $y$ shows that the ratio
depends only on $x,u$. Denote it by $h_x(u)$. Symmetry now gives
$F_{xy}(u,v)=c_{xy}h_x(u)h_y(v)$.
The first identity forces $h_x(u^x)h_x(u)=k_x$ to be constant.
Rescale each $h_x$ by $k_x^{-1/2}$, adjusting the $c_{xy}$ accordingly.
The new constants are signs and satisfy $c_{xy}c_{yw}=c_{xw}$ on
pairwise distant triples. Their product around any cycle of distant
pairs is one, by taking a vertex distant from the entire cycle and
multiplying the triangle identities. The graph of distant pairs is
connected, so $c_{xy}=\epsilon_x\epsilon_y$ for vertex signs obtained
by multiplying along paths from a base vertex.

Absorbing these signs into the rescaled functions gives $q_x$ with
$q_x(t^x)q_x(t)=1$ and $F_{xy}=q_xq_y$ on distant pairs. For any pair
insert a vertex $w$ distant from both to obtain
\[
 F_{xy}(t)=F_{xw}(t^{wy})F_{wy}(t)=q_x(t^y)q_y(t)=q_y(t^x)q_x(t).
\]
Thus the single-bit phases commute under successive flips. On finite
configurations define $H(\varnothing)=1$ and
$H(A\mathbin{\triangle}\{x\})=q_x(1_A)H(A)$, where $1_A$ denotes
the indicator configuration. The two flip identities ensure that $H$
is well defined.

For each nonempty finite set $A$ put
\[
 d_A=\prod_{B\subseteq A} H(B)^{(-1)^{|A|-|B|}}.
\]
If $x,y\in A$ are more than $R$ apart, pairing terms first with and
without $x$ leaves factors $q_x(1_B)^{\pm1}$ that cancel in pairs with
and without $y$. Hence $d_A=1$ unless $\operatorname{diam}(A)\le R$.
Use a diagonal gate applying $d_A$ when all bits of $A$ are one.
These gates commute and have uniformly bounded overlap, so they form a
finite-depth circuit. Its phase on a finite configuration $B$ is
$\prod_{\varnothing\ne A\subseteq B}d_A=H(B)$ by inclusion--exclusion.
The ratio for a pair flip is therefore $F_{xy}$, and this local identity
extends to all configurations. Conjugation by the circuit agrees with
$\delta$ on both hopping families and fixes the barred families, which
proves the claim.
\end{proof}

\section{The half-plane index of the semion}\label{sec:edge}

\begin{proposition}\label{prop:semion}
There is a half-plane truncation $t$ of the semion exchange with
$\ind(t^2)=2$ in the rightward convention. In particular $I(s)=[2]$.
\end{proposition}

Apply Lemma~\ref{lem:phase} to write $\tau=\delta U$. Truncate this
particular circuit to the upper half-plane. Keep every matching gate
with both dual vertices in $y\ge0$ and use the same endpoint convention
for the controlled corrections. Keep the diagonal
gates whose indexing sets are inside that half-plane. All supports
differ from their indexing sets by a bounded amount. This gives a
truncation $t$ in the sense of \cite{Y}. Put $\beta=t^2$, which acts
trivially outside a horizontal strip since $\tau^2=1$.

\subsection{One shifting bit per boundary cell}
Let $m_n=(2n,0)$. The four matchings move $m_n$ to $m_{n+1}$.
The first and third steps move right and the other two partners
are missing. Every other vertex returns to itself, including odd
vertices on $y=0$ which traverse the square above them.
The controlled corrections act on $D$-words and on $g$ by multiplication by
signs depending on $z$ only. This follows by checking the two control
sectors separately, as all these operators commute with $z$.
The diagonal circuit leaves these words unchanged.

For each $j\in\Z$ put $u_j=m_{2j}$, $v_j=m_{2j+1}$. Choose a Hermitian
involution $P_j$ proportional to the product of $D$'s on the length-two
path joining them. Put $Q_j=P_jg_{u_j}g_{v_j}$. The two endpoint
anticommutations make this another Hermitian involution.
Moving endpoints for two cycles and reducing closed paths by
\eqref{eq:flux} gives
\begin{equation}\label{eq:motion}
 \beta(P_j)=P_{j+1}\epsilon_j(z),\qquad
 \beta(Q_j)=Q_j,\qquad
 \beta(g_w)=g_w\epsilon'_w(z)\quad (w\notin\{m_n\}).
\end{equation}
In fact $Q_j$ commutes with every $D_e$ and $z_w$. Each $\epsilon$ is
a local sign because the images are Hermitian and differ only by
a scalar times loop signs. All $z$ and barred loops remain fixed.

Replace the independent loop coordinates $g,g'$ by $g,z$ and then
replace $g_{u_j},g_{v_j}$ by $P_j,Q_j$ in each pair. This is a local
change of commuting generators. It is implemented in the second step by
\[
            K_0=\prod_j\frac{1+P_jg_{u_j}}{\sqrt{2}},
\]
with a bounded coloring of the overlapping supports.
The factors are unitary since $P_jg_{u_j}$ is skew-adjoint and
squares to $-1$. They commute for distinct pairs, as the endpoint
sets are disjoint. Their adjoint action sends $g_{u_j}$ to $P_j$ and
$g_{v_j}$ to $Q_j$ and fixes all the other chosen coordinates.
The rotation uses the full plane, as do the loop commutant
computations below. It follows from Lemma~\ref{lem:mas} that the rotated family generates
its own commutant in the local algebra.

\subsection{Computing the index without assuming independent physical qubits}
A single $P_j$ need not admit a local flip fixing all other coordinates.
There is, however, a local simultaneous flip of $P_j,P_{j+1}$ fixing
the rest. Conjugate a $D$-path from $u_j$ to $u_{j+1}$ by $K_0$.
Before this rotation it flips just $g_{u_j}$ and $g_{u_{j+1}}$ in the
family $g,z$ and the barred loops. The paths have uniformly bounded length.

Add one ancillary qubit per pair, with diagonal bit $b_j$. Let $p_j$
be the bit of $P_j$ and let $\mathcal S$ shift the coordinate symbols
by $j\mapsto j+1$. To realize the transformation
$(p,b)\mapsto(\mathcal S p,\mathcal S^{-1}b)$ over $\F_2$, use the four updates
\[
 \begin{aligned}
 b&\gets b+p, & p&\gets p+(1+\mathcal S)b,\\
 b&\gets b+\mathcal S^{-1}p, & p&\gets p+(1+\mathcal S)\mathcal S b .
 \end{aligned}
\]
The formulas are evaluated from left to right, top to bottom.
After the first row the new $p$ is $\mathcal Sp+(1+\mathcal S)b_{\rm old}$.
The third update yields $\mathcal S^{-1}b_{\rm old}$, so the last
one cancels the extra term. Each update of $b$ is a controlled
ancilla flip. Each update of $p$ uses the simultaneous flips just
constructed, controlled by one ancilla bit each. Bounded coloring
suffices even if the implementing gates acquire phases in different
orders, because the specified actions on these coordinates commute
within an update. Explicitly, if $\alpha_i(X)=M_i X$ on the column $X=(p,b)^T$
for update $i$, take $\alpha_1\circ\alpha_2\circ\alpha_3\circ\alpha_4$.
This sends $X$ to $M_4M_3M_2M_1 X$ by substitution.

Thus there is a strip circuit $C$ shifting the $P$ coordinates by one
cell and the ancilla diagonal coordinates in the opposite direction,
fixing all other coordinates. Compose $C$ with the full right shift
of the ancilla qubits to give $\rho$. It shifts just the $P$ coordinates
in this commuting family and has index $2$ in the right-shift convention.

Consider $\gamma=\rho^{-1}(\beta\otimes\id)$. Equation~\eqref{eq:motion}
implies that every coordinate of the enlarged commuting family is fixed
by $\gamma$ up to a sign depending only on $z$, and $z$ is fixed.
Thus $\gamma^2$ fixes the family pointwise. To see that its index is
one, let $O$ run over the rotated order-four hopping generators from
all copies and chiralities, together with ancilla Pauli generators.
They normalize the commuting algebra $\mathcal D$, since the
unrotated hoppings flip loop signs. For $d\in\mathcal D$ we have
$\gamma^2(O)d\gamma^2(O)^\dagger=\gamma^2(OdO^\dagger)=OdO^\dagger$.
Hence $O^\dagger\gamma^2(O)$ commutes with $\mathcal D$ and belongs
to it by maximality. Adjoining ancillary diagonal coordinates preserves
this maximality by expansion in ancillary matrix units. Writing this operator as $F_O$ gives
\[
                         \gamma^{2n}(O)=O F_O^n .
\]
The support bound is independent of $n$ because $F_O$ is fixed and
supported near $O$. Bounded local generation transfers this bound to
all single-site algebras. Here the support calculation takes place in the plane including
the extra bits. Since $\gamma$ is supported on a strip, its restriction
to that strip has the same uniform range bound for its even powers.
The strip in this construction has uniformly bounded cell dimension.
A fixed range therefore bounds the GNVW indices of these powers above
and away from zero by the support-algebra formula
\cite[Theorem~9]{GNVW}. Multiplicativity
forces $\ind(\gamma)=1$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:semion}]
Since $\beta\otimes\id=\rho\gamma$, multiplicativity gives $\ind(t^2)=2$ for this orientation. Reversing the
index convention gives $1/2$ and the same square class. This proves
$I(s)=[2]$ without invoking a formula for quantum dimensions.
\end{proof}

\section{Four semions and the binary graph}\label{sec:four}

The binary graph in \eqref{eq:graphbinary} arises from the semion
algebra by a change of generators. The useful calculation is in
three copies. One linear combination has the opposite chirality,
and a correction by loop phases turns the two remaining combinations
into Pauli generators.

\begin{proposition}\label{prop:four}
Let $\mathcal S$ be the unbarred semion factor and
$\overline{\mathcal S}$ its complementary factor. There is a
locality-preserving $*$-isomorphism with locality-preserving inverse
\[
 \mathcal S^{\otimes 3}\simeq
 \mathcal B_{\rm F}\otimes\overline{\mathcal S}.
\]
Consequently $4s=f$, and $s$ has exact order eight.
\end{proposition}

\begin{proof}
\emph{Separating the opposite chirality.}
Write $a_e^{(j)},g_r^{(j)}$ for the generators and loops in
copy $j$. At every edge introduce the three words
\[
 b_e=a_e^{(1)}a_e^{(2)},\qquad
 b'_e=a_e^{(2)}a_e^{(3)},\qquad
 w_e=a_e^{(1)}(a_e^{(2)})^{-1}a_e^{(3)} .
\]
Their exponent matrix $P$ and Gram matrix are
\[
 P=\begin{pmatrix}1&0&1\\1&1&-1\\0&1&1\end{pmatrix},
 \qquad
 P^tP=\begin{pmatrix}2&1&0\\1&2&0\\0&0&3\end{pmatrix}.
\]
Since $\det P=3$ is a unit modulo four, these words recover the
original generators edge by edge. By \eqref{eq:comm} the
commutator exponents are multiplied by the entries of $P^tP$.
In particular $w$ commutes with $b,b'$ and its commutators are
the complex conjugates of those of $a$.

Set $h_r=g_r^{(1)}g_r^{(2)}$, $h'_r=g_r^{(2)}g_r^{(3)}$ and
$k_r=g_r^{(1)}g_r^{(2)}g_r^{(3)}$. The star identities of
Lemma~\ref{lem:labels}, including the power $-1$, give
\[
 S_r(b)=-h_r,\qquad S_r(b')=-h'_r,\qquad S_r(w)=-i k_r .
\]
The square of $w_e$ is the product of the two adjacent $k$'s,
and conjugation by $w_e$ flips precisely those $k$'s. Thus
$\bar a_e\mapsto w_e$ identifies $\overline{\mathcal S}$ with
the algebra generated by $w$. Indeed the same radical computation
as in Lemma~\ref{lem:labels} applies with $K$ replaced by $-K$,
and the displayed star and square relations fix the scalar words.
Faithfulness also follows by projecting a label of the $w$ family
onto its first copy.

\emph{Removing the fourth roots of unity.}
Put $X_r=(1-h_r)/2$, $Y_r=(1-h'_r)/2$. These are commuting
projections in the algebra generated by $b,b'$. At the two incident
faces $b_e$ flips $Y$ and fixes $X$, while $b'_e$ flips $X$ and
fixes $Y$. Using the integer incidence matrices in \eqref{eq:data},
define
\begin{equation}\label{eq:fourphase}
 U_e=b_e\,i^{-\sum_r c_{er}X_r},\qquad
 V_e=b'_e\,(-1)^{\sum_r p_{re}X_rY_r}.
\end{equation}
Both operators are Hermitian involutions. For $U_e$ the phase
squares to the product of the two incident $h$'s, equal to $b_e^2$.
For $V_e$ the two phases in the square contribute
$(-1)^{X_rY_r+(1-X_r)Y_r}=h'_r$ at each incident face, canceling
$(b'_e)^2$.

Within either family the commutation sign of edges $e,e'$ is
$(-1)^{K_{e,e'}}$. For $U$ the phases commute with the bare words.
For $V$ the change of phase in either order is the product of $h'_r$
over the shared faces. For the mixed pair, moving the phases to
the right in $U_e V_{e'}$ and $V_{e'} U_e$ adds to the bare exponent
$-K_{e,e'}$ in powers of $i$, at each shared face $r$, the quantity
\[
 -c_{er}(1-2X_r)-2X_r(1-2Y_r)\equiv -c_{er}\pmod4 .
\]
Here $c_{er}=\pm1$. Since $K(2I+d_{\Z}p)=4J$ and
$Kd_{\Z}=2c$, the total exponent is $-(K+cp)_{e,e'}=-2J_{e,e'}$.
Reducing modulo two gives $p=c^\dagger$ and $K=cc^\dagger$.
Thus the binary commutation form in the order
$U_h,U_v,V_h,V_v$ is exactly
\[
 \Omega=\begin{pmatrix}cc^\dagger&J\\J^\dagger&cc^\dagger\end{pmatrix}
 \quad\text{over }\F_2[x^{\pm1},y^{\pm1}] .
\]

The phases in \eqref{eq:fourphase} can be undone locally. In fact
\[
 S_r(U)=-h_r,\qquad S_r(V)=-h'_{r-\hat x-\hat y}.
\]
For $U$ the signed phase vanishes by $d_{\Z}^\dagger c=0$.
For $V$, write the signed star as the unsigned product since
$V_e^2=1$. Each of the four adjacent faces occurs twice, so
collecting the phases on the right produces one $h'$ at each
of those faces. The unsigned $b'$ product is the signed star
$-h'_r$ times $(b'_{h_r})^2(b'_{v_r})^2
=h'_{r-\hat x}h'_{r-\hat y}$. The squares commute with every $b'$.
Multiplying the two contributions gives the stated result.

\emph{Tensor product and support bounds.}
Choose Hermitian Pauli representatives of the graph columns defining
$\mathcal B_{\rm F}$. Their ordered binary monomials form a basis,
since the shift coordinates distinguish all labels. Sending those
columns to $U,V$, and the complementary semion generators to $w$,
defines a surjective $*$-homomorphism onto $\mathcal S^{\otimes3}$
by the preceding relations and recovery formulas. To check
injectivity, denote an ordered $U,V$ monomial of label $z$ by $W_z$.
Since $\Omega$ is Laurent-invertible, for every coordinate $j$
the column $\Omega^{-1}\mathbf e_j$ gives a word whose conjugation
on $W_z$ has sign $(-1)^{z_j}$ and which commutes with all $w$'s.
In a finite relation $\sum_z W_z a_z=0$ with $a_z$ in the $w$
algebra, projecting onto these signs separates the summands.
Invertibility of $W_z$ forces each $a_z=0$.

In the graph algebra, Pauli expansion reads the generator labels
off the shift coordinates on the original support. In each semion
factor, Lemma~\ref{lem:labels} gives word recovery on a uniformly
bounded enlargement of that support. For tensor products on separate
spin systems these bounds still apply, since taking linear slices
on one system preserves the support in the other. Thus the local
generator substitutions in both directions give bounded spread on
arbitrary finite sets, including disconnected ones. This proves the
claimed isomorphism. Passing to the Brauer group gives $3s=f-s$.
Since $f$ has order two, $s$ has order eight.
\end{proof}

\subsection{A direct check at the prime two}
The identity $I(f)=[1]$ also has a short proof independent of the semion
calculation. In fact every planar invertible factor generated by qubit
Paulis has trivial square class. This addresses the truncation issue
in \cite[Remark 7.6]{Y}.

Let $V_2$ be the finitely supported Pauli label space over $\F_2$ with
its symplectic commutator pairing. The factor and commutant give an
orthogonal direct sum on labels. Indeed the commutant is spanned by
Pauli words commuting with every generator of the factor, by simultaneous conjugation characters.
Local factorization of each Pauli and independence of Pauli words
give a decomposition of its label with the same support bound.
The two summands have zero intersection since the center is scalar.
Thus the projection $P$ onto the factor is self-adjoint and has
finite propagation. Write $\Delta v=(v,v)$ and
$\Delta^\dagger(v,w)=v+w$. Here $\dagger$ denotes the adjoint
for the symplectic pairings. The swap has label map
$1+\Delta P\Delta^\dagger$. For the site projection $\chi$ onto a half-plane
use instead
\[
 T=1+N,\qquad N=\Delta\chi P\chi\Delta^\dagger .
\]
Here $N^\dagger=N$ and $N^2=0$ since $\Delta^\dagger\Delta=0$.
Thus $T$ is a symplectic involution. Choose Hermitian Pauli lifts
of the images of the individual $X,Z$ generators, matching the exact
swap and identity deep in the respective halves. They obey all the
Pauli relations. Invertibility on labels gives an automorphism $t$
of bounded spread. Its square acts only by signs on those generators,
hence is a layer of on-site Pauli conjugations in the strip.
It has index one. This includes the three-fermion factor of \cite{KLH3}.

\section{Two copies of the level-four pump}\label{sec:u4}

Let $u$ denote the pump of the unbarred $U(1)_4$ factor of
\cite[Appendix~G]{S}, with the same pumping direction as for $s$.
We separate one ordinary qubit per edge from two copies of this factor.
The remaining algebra consists of two semion factors. Keeping track of
the qubits in this decomposition also determines the swap index.

\begin{proposition}\label{prop:level-four}
In the stable unitary group one has
\[
                  2u=2s,\qquad I(u)=[1].
\]
In particular $\langle s,u\rangle=\langle u\rangle\oplus\langle s-u\rangle
\simeq\Z/8\oplus\Z/2$.
\end{proposition}

\subsection{A local tensor decomposition}

Use $A_e,G_r$ for the reduced order-eight hoppings and order-four
loops of the level-four factor. Primes denote the second copy.
We first work on square tori of sufficiently large even side length.
All colorings will be periodic, and we take side lengths divisible
by their periods. In this subsection $E$ denotes the free abelian
group of integer edge patterns on such a torus. In particular the
integer coefficient calculations of Lemma~\ref{lem:labels} apply
before passing to the finite groups of monomial labels.

For an edge $e$ with incident faces $j,k$, put
\[
           T_e=A_e^2G_jG_k,\qquad Z_e=T_eT'_e.
\]
By \cite[Eq.~(328)]{S}, $A_e^2$ anticommutes with both $G_j$ and
$G_k$, and $A_e^4=G_j^2G_k^2$. Hence $T_e^2=1$. The $Z_e$ are
commuting involutions. Indeed, $T_e$ has label $L_0\mathbf e_e$,
where $\mathbf e_e$ is the elementary edge pattern. By $KL_0=4J$,
the commutator of a word of label $t$ with a product of $T$'s
of exponent pattern $r$ is $(-1)^{t^T Jr}$, with matrices here
acting on the integer edge coordinates. The two copies give the
same sign, so it cancels in the commutator of two $Z$'s.

Since $J$ is a signed permutation, there is a permutation $\pi$ of
bounded displacement such that $X_e=A_{\pi(e)}$ flips $Z_e$ and
commutes with every other $Z$. In particular all joint bit patterns
occur, and the label group of the $Z$'s is
\[
 W=\{(L_0r,L_0r):r\in E/2E\}
       \ \subset\ (E/2L_0E)^2 .
\]
The $X_e$ need not commute. We now replace them by actual qubit
flips and identify the algebra commuting with the resulting qubits.

Let $\Pi_b$ be the joint projector on $Z_e=(-1)^{b_e}$ for all $e$.
Fix an ordering by a finite coloring in which the $X_e$ of any one
color have disjoint supports. Write $U(b)=\prod_e X_e^{b_e}$ in this
order. Call an operator in the doubled unbarred factor \emph{neutral}
if it commutes with every $Z_e$. For neutral $Y$ set
\begin{equation}\label{eq:level-four-split}
 \widehat X_e=\sum_b U(b+\mathbf e_e)U(b)^*\Pi_b,\qquad
 \widehat Y=\sum_b U(b)YU(b)^*\Pi_b .
\end{equation}
Addition in the first expression is binary. The operators
$E_{bc}=U(b)\Pi_0U(c)^*$ are matrix units since $U(b)$ carries sector
zero onto sector $b$. In these coordinates $\widehat X_e$ is the
ordinary flip of bit $e$, and $\widehat Y$ acts on every sector by
the same restriction $\Pi_0Y\Pi_0$. In particular $Y\mapsto\widehat Y$
is a unital $*$-homomorphism on the neutral algebra, sends each $Z_e$
to $1$, and has image equal to the commutant of the qubits within
the doubled factor. Indeed every element of the zero corner is
itself neutral, and the matrix units transport it to all other corners.

The neutral monomials have labels in $W^\perp$. The commutator formula
above says that a pair of labels is in $W^\perp$ exactly when its
two entries agree modulo two. Thus there is an isomorphism
\begin{equation}\label{eq:level-four-quotient}
   (E/L_0E)^2 \longrightarrow W^\perp/W,\qquad
   (r,t)\longmapsto (r+t,r-t)\pmod W .
\end{equation}
Changing either input by $L_0k$ adds an element of $W$. For the
inverse, choose integer representatives of the output pair and take
half their sum and half their difference. Changing either representative
by $2L_0k$, or both by $L_0k$, leaves these halves unchanged modulo
$L_0E$. The pairing induced from the two copies of $-K/8$ is the
orthogonal sum of two copies of $-K/4$. In particular it has zero
radical. Distinct quotient labels therefore give linearly independent
hatted monomials, since they have distinct conjugation characters.
These monomials span the commutant, as averaging conjugations by the
$Z_e$ retains exactly the neutral words.

For clarity we verify the scalar relations in this identification.
Write
\[
 \begin{aligned}
 P_e&=\widehat{A_e A'_e}, & Q_e&=\widehat{A_e(A'_e)^{-1}},\\
 B_r&=\widehat{G_rG'_r}, & H_r&=\widehat{G_r(G'_r)^{-1}}.
 \end{aligned}
\]
The signed star of $Z$ at $r$ is $(G_{r-\hat x-\hat y}G'_{r-\hat x-\hat y})^2$.
Indeed $S_r(A^2)=-G_r^2$ by Lemma~\ref{lem:labels}, and the loop
decorations in $S_r(T)$ contribute the exponent pattern
$p d_{\Z}=2x^{-1}y^{-1}-2$. Moving the loops past the squared
hoppings produces only signs, which cancel between the two copies.
Applying the hat homomorphism gives $B_r^2=1$, and $H_r^2=B_r^2$
because $(G'_r)^4=1$. From $Z_e=T_eT'_e=T_e(T'_e)^{-1}$ and
the star identities for powers $1$ and $-1$ we get
\[
     P_e^2=B_jB_k,\qquad Q_e^2=H_jH_k,\qquad
     S_r(P)=i B_r,\qquad S_r(Q)=i H_r.
\]
These are precisely the semion relations. Lemma~\ref{lem:labels}
ensures that the scalar relations, together with the commutators,
suffice also on the torus. Hence~\eqref{eq:level-four-quotient}
identifies the commutant with two copies of the semion factor.

\paragraph{Uniform locality.}
For a neutral monomial $Y$, the second sum in~\eqref{eq:level-four-split}
equals $Y$ times a diagonal phase depending only on bits whose $X$'s
meet the support of $Y$. In the first sum write
$U(b)=U_{<e}(b)X_e^{b_e}U_{>e}(b)$. The multiplier of $\Pi_b$ is
\[
           U_{<e}(b)X_e^{1-2b_e}U_{<e}(b)^* .
\]
It differs from $X_e^{1-2b_e}$ only by scalar commutators with nearby
hoppings. This proves uniform locality of all new generators.
Conversely a neutral monomial is recovered from its hat by undoing
the diagonal phase. For a pair of neutral word labels, the half-sum
and half-difference in~\eqref{eq:level-four-quotient} can be taken on
the original integer patterns, without enlarging their support.
This expresses its hat, up to scalar, in nearby $P,Q$ generators.
In particular $X_e^2$ is recoverable locally. The displayed multiplier
then recovers $X_e$ from $\widehat X_e$ by undoing its scalar phase
and multiplying on the right by $(X_e^2)^{b_e}$ in each input sector.
Concretely, if the multiplier above is $\lambda_e(b)X_e^{1-2b_e}$,
then
\[
 X_e=\widehat X_e\sum_b\lambda_e(b)^{-1}(X_e^2)^{b_e}\Pi_b .
\]
The sum is local because its coefficients depend only on the nearby
bits. All first-copy hoppings are among the $X_e$, and $A'_e$ is
recovered using $A_eA'_e$.

By the word recovery statement of Lemma~\ref{lem:labels}, these
generator bounds give uniform support bounds on arbitrary local
operators in both directions, including operators on disconnected
sets. The formulas stabilize on every fixed finite patch as the torus
grows. They therefore give inverse locality-preserving isomorphisms on
the plane. The extracted qubits are an ordinary tensor product factor,
proving $2u=2s$.

\subsection{The swap in the split coordinates}

Let $\tau$ swap the two unbarred factors and fix their commutants.
It fixes each $Z_e$. On the zero corner it preserves the first semion
family and inverts the second. More precisely, the automorphism
$\widehat Y\mapsto\widehat{\tau(Y)}$ fixes $P_e$, sends $Q_e$ to
$Q_e^{-1}$ and fixes $H_r=H_r^{-1}$. It is implemented on the
commutant of the extracted qubits by the circuit
\[
        D=\prod_r i^{\eta_r(1-H_r)/2},\qquad
        \eta_r=(-1)^{r_x+r_y}.
\]
Indeed $Q_e$ flips the two incident $H$ bits. Their checkerboard
signs are opposite, so the ratio of phases is $H_jH_k=Q_e^2$.
All the gates of $D$ commute and their supports have bounded overlap.

To identify the swap on the full algebra one must also compute its
action between sectors. For each bit pattern let
\[
       Y_b=U(b)^*\tau(U(b)),\qquad V(b)=\widehat{Y_b},
       \qquad V=\sum_b\Pi_b V(b).
\]
The operator $Y_b$ is neutral since $U(b)$ and $\tau(U(b))$ flip
the same bits. For every neutral $Y$ we have
\[
 \tau(E_{bc}\widehat Y)
       = E_{bc}\,\widehat{Y_b\,\tau(Y)\,Y_c^*}
       = VD(E_{bc}\widehat Y)D^*V^* .
\]
For the first equality write $E_{bc}\widehat Y=U(b)\Pi_0 Y U(c)^*$
and use $\tau(U(b))=U(b)Y_b$. These elements span the doubled
factor and the implementing gates lie in it, so $\tau=\Ad(VD)$ on
the full physical algebra.

The dependence of $V(b)$ on $b$ is local. With the ordering used
for $U$ and multiplicative commutator $[X,Y]=XYX^*Y^*$, one has
\[
 V(b)=
 \left(\prod_{e<d}[X_d^*,X_e^*]^{b_e b_d}\right)
 \prod_e Q_{\pi(e)}^{-b_e}.
\]
The scalar factors arise by reversing the order of the adjoints in
$U(b)^*$ before pairing the two copies. Only neighboring supports
give nontrivial factors. The scalar prefactor must be kept because it is evaluated on a
superposition of control sectors. The last product is implemented by gates
controlled by the extracted bits, in the indicated order.
The coloring may be chosen sufficiently fine at the outset to
separate the supports of these gates within each color, since the
bounds in~\eqref{eq:level-four-split} are independent of the ordering.
Thus $V$ is a finite-depth circuit, including its scalar phase gates.

Let $R$ be a horizontal band of faces in a large torus. Keep the
gates of $D$ indexed by $R$, and in the formula for $V$ replace
$b_e$ by zero unless both endpoints of the dual edge $\pi(e)$ lie
in $R$. Denote the resulting circuits by $D_R,V_R$. In every sector
$b$, the restricted control pattern $\tilde b$ gives $V(\tilde b)$.
Conjugation by $D_R$ acts on every retained $Q$ exactly as conjugation
by $D$. Since $\tau(Y_{\tilde b})=Y_{\tilde b}^*$, this proves
\[
       D_R V_R D_R^*=V_R^*,\qquad
       (V_R D_R)^2=D_R^2,\qquad (V_R D_R)^4=1 .
\]
Let the torus size and the widths of the band and its complement tend
to infinity, keeping one boundary fixed. The bounded-depth rules
give a half-plane truncation $t$ of $\tau$ on the plane.
The last identity passes to the action on each local observable,
so the strip automorphism $t^2$ has order dividing two. Its positive
rational index is one by multiplicativity. This gives $I(u)=[1]$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:level-four}]
The identity $2u=2s$ gives $4u=4s=f\ne0$ and $8u=0$.
The difference $s-u$ is killed by two and has square class $[2]$,
whereas $I$ vanishes on $\langle u\rangle$. Hence $s-u$ has order
two and generates a subgroup disjoint from $\langle u\rangle$.
\end{proof}

\section{The pointed Witt embedding}\label{sec:witt}

A metric group consists of a finite abelian group $M$ and a function
$q:M\to U(1)$ with $q(nx)=q(x)^{n^2}$ whose polarization
$b(x,y)=q(x+y)/(q(x)q(y))$ is a perfect bicharacter.
For any subgroup $H$ on which $q=1$, the reduction
$(H^\perp/H,\bar q)$ represents the same Witt class. The group
$\Wpt$ uses orthogonal sum and these reduction relations. Complex
conjugation gives the inverse by reduction along the diagonal.
The primary subgroups are mutually orthogonal by coprimality, and
every reduction splits into its primary parts. We use the description
of the summands in \cite[\S5.3, following Proposition~5.17]{DMNO}.

\subsection{Presentations at the primes}

For $p$ odd, the assignment on lines in the introduction gives a
homomorphism $W(\F_p)\to\Wpt(p)$. Indeed a subspace on which the
form vanishes is isotropic for the exponentiated form, and reduction
commutes with this identification. It is onto since the cyclic
order-$p$ lines generate. To recall the source calculation, a binary
form $ax^2+by^2$ with $ab\ne0$ represents every nonzero $t$.
The two sets of values $ax^2$ and $t-by^2$ each have $(p+1)/2$
elements and hence intersect. Consequently every nonsingular
ternary form is isotropic. Splitting off hyperbolic planes leaves
dimension at most two. There are two isometry classes of lines
and one anisotropic binary class, represented by $\langle1,d\rangle$
with $-d$ nonsquare. Indeed one can split off a vector of norm one,
and the condition fixes the square class of $d$. Including zero
gives at most four Witt classes. The target has order four by
\cite{DMNO}, so this is an isomorphism. The double of a line is
hyperbolic precisely when $-1$ is square. Thus $W(\F_p)$ has the
group structure stated in \eqref{eq:global}, and its even-dimensional
subgroup has order two.

At the prime two the generators are $S,U$ of the introduction.
In $U\oplus U$ reduce by the isotropic
subgroup generated by $(2,2)$. Its orthogonal consists of pairs
with even sum. The classes of $(1,1)$ and $(1,-1)$ in the quotient
are independent and orthogonal, both of value $i$. Thus $2U=2S$.
In $4S$ reduce by the all-ones vector. The orthogonal is the
even-weight subspace and the three nonzero cosets each have a
representative of weight two. All three have value $-1$, giving
the three-fermion metric group. Its double has an isotropic diagonal
equal to its orthogonal, so $8S=0$.

For an explicit independence check the normalized Gauss sum
$|M|^{-1/2}\sum_{x\in M}q(x)$ and the order modulo squares are
unchanged under reduction. Summing along $H$-cosets cancels all
terms off $H^\perp$ and gives the factor $|H|$ on the surviving
cosets, while $|M|=|H|^2|H^\perp/H|$. Both invariants multiply
under orthogonal sum. The normalized sums of $S,U$ are each $\zeta$,
and their square classes are $[2]$ and $[1]$. Thus $U$ and $S-U$
have independent orders eight and two, giving
$\Wpt(2)=\langle U\rangle\oplus\langle S-U\rangle$.

\begin{proof}[Proof of Theorem~\ref{thm:embedding}]
Propositions~\ref{prop:semion}, \ref{prop:four}
and~\ref{prop:level-four} give the presentation just found at two.
Theorem~\ref{thm:obs} supplies the maps at all odd primes. To check
independence, suppose
\[
         n u+b(s-u)+\sum_{p>2} x_p(Q_p)=0,
         \qquad 0\le n<8,\quad 0\le b<2 .
\]
Use additive notation for $V$. By \cite[Theorem~6.11]{Y} a graph
line at $p$ has invariant $[p]$. Applying $I$ gives
\[
              b[2]+\sum_{p>2}(\dim Q_p)[p]=0 .
\]
Prime valuations modulo two give $b=0$ and every $\dim Q_p$ even.
Doubling the relation now kills each odd-prime term. Since $u$
has order eight, $n$ is zero or four. Substitute $4u=f$ and
apply Theorem~\ref{thm:obs} once more. It gives $n=0$ and all
odd forms metabolic, proving injectivity. The order modulo squares
is a homomorphism on Witt classes by the reduction formula above,
and agrees with $I\iota$ on the generators.
\end{proof}

The class $S-U$ has normalized Gauss sum one and gives a nonzero
lattice pump. The class $U$ has trivial order modulo squares and
gives a pump of order eight. Neither invariant alone certifies
the embedding.

\begin{corollary}[Equality test for finite stacks]\label{cor:stack}
Write a difference of two stacks of the indicated pumps as
$A s+B u+\sum_{p>2}x_p(Q_p)$, replacing negative graph terms by
their opposite lines. This difference vanishes precisely when
\[
 A+B\equiv0\pmod8,\qquad A\equiv0\pmod2
\]
and, at every odd prime, $\dim Q_p=2m_p$ is even and
$(-1)^{m_p}\det Q_p$ is a square in $\F_p^\times$.
\end{corollary}
\begin{proof}
At two use $(A+B)u+A(s-u)$. In even dimension the signed determinant
is unchanged modulo squares on splitting off a hyperbolic plane.
It is square for dimension zero and nonsquare for an anisotropic
binary form. The reduction above leaves just those possibilities.
\end{proof}

\section{The image of Weyl Clifford automata}\label{sec:weyl}

We now determine precisely which part of the preceding subgroup is
realized by Clifford automata in dimension three. In doing so we obtain
a reduction formula for arbitrary mixtures of cyclic orders in every
dimension $d\ge2$. All comparisons of classes take place in $G_d$,
allowing unrestricted unitary gates. For the different problem of
classifying Clifford automata modulo Clifford circuits and separated
automorphisms, see \cite{catY}.

\subsection{Prime label spaces}

At site $i$ take the Hilbert space $\ell^2(A_i)$ for a finite abelian
group $A_i$. Translations and multiplication by characters give the Weyl
words, with arbitrary scalar phases allowed. A Weyl Clifford QCA permutes
these words in both directions. Write $C_d^{\rm W}\subseteq G_d$ for
the subgroup of their classes. Stacking uses the direct product of the
site groups. Neither the orders nor the exponents of the groups need
be bounded uniformly.

The group of labels modulo phases and its commutator pairing are
\[
 L=\bigoplus_i (A_i\oplus\widehat A_i),\qquad
 \langle(x,z),(x',z')\rangle
      =\sum_i \big(z_i(x'_i)-z'_i(x_i)\big)\in\Q/\Z .
\]
The commutator is the exponential of $2\pi i$ times the pairing.
We write $T$ for the label map of an automaton $\alpha$. Conversely,
every pairing-preserving label automorphism with bounded spread in
both directions lifts to such a QCA. Decompose each site group into
cyclic factors and rephase the images of their individual shift and
clock generators to preserve their orders. The power and commutation
relations present each finite tensor product of matrix algebras.
The inverse on labels gives surjectivity and inverse locality.
Periodic labels admit periodic choices. Two lifts differ by a
character of the label group, implemented by on-site Weyl conjugations
by perfectness at each site. This includes the prime two.

For a prime $p$ and $a\ge1$ put $L[p^a]=\ker(p^a:L\to L)$ and
\begin{equation}\label{eq:weyl-filtration}
 V_{p,a}(L)=
 \frac{L[p^a]}{L[p^{a-1}]+pL[p^{a+1}]},\qquad
 (\bar v,\bar w)_{p,a}=p^{a-1}\langle v,w\rangle
 \ \in\ (\tfrac1p\Z)/\Z\simeq\F_p .
\end{equation}
Both denominator terms pair trivially after the indicated scaling.
On writing $A_i$ as a product of cyclic prime-power groups, a cyclic
register of order $p^b$ has label pair
$H_b=(\Z/p^b)^2$ with pairing $(zx'-z'x)/p^b$.
For $b<a$ the first denominator term removes the pair, and for
$b>a$ the second one does. At $b=a$ the quotient is $H_a/pH_a$
with the standard symplectic form over $\F_p$. Other primes contribute
nothing. Thus $V_{p,a}$ is the label space of one $p$-dimensional
qudit at the same site for each cyclic register of order exactly $p^a$.
An empty site carries the trivial algebra.

The induced map $V_{p,a}(T)$ and its inverse have the original spread
bounds, since representatives can be taken site by site. Denote any
Weyl lift by $\alpha_{p,a}$. Its class is independent of the choices.
In addition to the freedom of phases, changing symplectic bases on
these finite site spaces gives on-site conjugations, which do not
alter a stable class. The construction makes sense even when only
a few sites carry registers of a given order.

\begin{theorem}\label{thm:weyl}
For $d\ge2$, every Weyl Clifford QCA satisfies
\begin{equation}\label{eq:graded-reduction}
 [\alpha]=\sum_p\ \sum_{\substack{a\ge1\\a\ {\rm odd}}}
                [\alpha_{p,a}]\qquad\text{in }G_d ,
\end{equation}
with only finitely many nonzero summands. Let $C(d,p)$ be the stable
translation-invariant prime Clifford group of \cite{H}, modulo
Clifford circuits and shifts and allowing coarser translation cells.
The natural map
\[
              \bigoplus_p C(d,p)\longrightarrow C_d^{\rm W}
\]
is surjective, and is an isomorphism for $d=3$. In particular,
\[
 C_3^{\rm W}=\langle f\rangle\oplus
 \bigoplus_{p\ {\rm odd}}\langle x_{p,k}:k\in\F_p^\times\rangle
 \ \simeq\ \Z/2\oplus\bigoplus_{p\ {\rm odd}} W(\F_p).
\]
In every even dimension $d\ge2$ one has $C_d^{\rm W}=0$.
\end{theorem}

For example, a rule using only cyclic $p^a$ registers represents zero
when $a$ is even. For odd $a$ its class equals that of the reduction
of its label map modulo $p$. For mixed orders one must use
\eqref{eq:weyl-filtration}. Merely reducing the entire label group
modulo $p$ would lose the distinction between the exponents.

\subsection{Simultaneous periodization}

\begin{lemma}\label{lem:weyl-period}
There is a translation-invariant Weyl Clifford QCA $\alpha'$ with
$[\alpha']=[\alpha]$ and $[\alpha'_{p,a}]=[\alpha_{p,a}]$ for all
$p,a$.
\end{lemma}
\begin{proof}
Cut normal to one coordinate, with a collar wide enough for the rule
and its inverse. The two half-space algebras and their images are
spanned by subsets of the Weyl basis. Intersecting the images with
the collar algebra selects the basis words in the collar. The two
boundary factors thus have label groups $B,C$, and the full collar
label group is their orthogonal direct sum $B\oplus C$. Indeed,
products of the two bases are a basis by the tensor factorization,
and each product is itself a Weyl word up to scalar. The projections
onto $B,C$ have bounded spread by local reconstruction and uniqueness
of the Weyl expansion.

Pump the first factor. On the new system, consisting of repeated
copies of the collar, this shifts the $B$ labels by one sheet and
fixes the $C$ labels. Thus the pump preserves Weyl words in both
directions, and \eqref{eq:boundary} gives equality of classes.
To compare the induced prime rules, let $L_-$ be the labels of
the input lower half-space and $L_{\rm in}$ the labels strictly
below the output collar. The cut gives
\[
                 T(L_-)=L_{\rm in}\oplus B .
\]
Both sides are direct summands of the full label group. The functor
$V_{p,a}$ respects direct sums and isomorphisms, so
\[
 V_{p,a}(T)\big(V_{p,a}(L_-)\big)
       = V_{p,a}(L_{\rm in})\oplus V_{p,a}(B).
\]
In particular the boundary labels of the induced prime rule are exactly
$V_{p,a}(B)$, with complement $V_{p,a}(C)$. The induced map on
the pump shifts the former and fixes the latter, hence is a lift of
the prime pump on labels. The possible phase discrepancy is on-site.

Here a new site consists of the finitely many original sites of
one collar column. Formula~\eqref{eq:weyl-filtration} acts on those
sites separately and then takes their direct sum. The column is
placed at its transverse coordinate, and a copy is used on each
new sheet. This is precisely the site system for the prime pump.
In particular, the local projections on labels remain local after
applying $V_{p,a}$, without a choice of spatial bases for $B,C$.

Each replacement gives translation symmetry normal to the chosen
cut. Any previous coordinate translation parallel to the cut
preserves the two factors and hence the new symmetry persists along
with the previous ones. Use identical copies of the collar data in
each sheet. Running through all $d$ directions gives the assertion.
The resulting cell is finite, so all but finitely many $V_{p,a}$
are now zero.
\end{proof}

\subsection{Removing a pair of powers}

We record the circuit argument that permits evaluation of a commuting
family of clock operators without losing the action between their
joint eigenspaces.

\begin{lemma}\label{lem:weyl-controls}
Suppose there are boundedly many $p$-dimensional control registers
per site and a residual spin system. Let $\delta$ fix all individual
control clocks and induce the identity on their commutant after
evaluating the diagonal control algebra at configuration zero.
Then $\delta$ is a circuit.
\end{lemma}
\begin{proof}
Write $X_i$ for the shift on control $i$ and $R_i=\delta(X_i)X_i^*$.
It commutes with all control clocks, so at a configuration $n$ its
coefficient $R_i(n)$ is a residual unitary supported near $i$ and
depending only on nearby control values. For a finite configuration
$n$ let $V(n)$ be the matrix element of
$\delta(\prod_i X_i^{n_i})$ from zero to $n$ on the controls.
This is a calculation on any finite set containing the input and
output supports. The operator increments control configurations by
$n$, so $V(n)$ is unitary. Multiplicativity gives
\[
              V(0)=1,\qquad V(n+e_i)=R_i(n+e_i)V(n),
\]
including increments through zero modulo $p$.

Color the controls so that these bounded neighborhoods are disjoint
within each color. In color order, build $n$ from zero. At control
$i$ apply the successive multipliers for the increments $1,\ldots,n_i$,
evaluating earlier colors at their actual values, $i$ at the current
increment, and all unprocessed neighbors at zero. This is a single
local gate diagonal in the controls, acting trivially if $n_i=0$.
The circuit has value $V(n)$ on every finite configuration. Its
conjugation agrees with $\delta$ on $X_i$ by the recursion.
For any residual observable $O$, the commutation of $\delta(O)$
with $\delta(\prod_i X_i^{n_i})$ gives
$\delta(O)(n)=V(n)O V(n)^*$ by the hypothesis at zero. Thus the
actions agree on every generator. Finite configurations suffice
because the two actions on each local observable use finitely many
control values.
\end{proof}

After Lemma~\ref{lem:weyl-period} we may use a finite list of
prime-power registers per cell. Primary parts of the label group
are characteristic. Each primary algebra is therefore preserved,
since its words span it, and the automorphism splits as the tensor
product of its restrictions. Fix $p$ and suppose the largest
exponent is $e\ge2$. Define the characteristic isotropic subgroup
$D=p^{e-1}L$ in this primary label group. On every order-$p^e$
register it is generated by the labels of $X^{p^{e-1}},Z^{p^{e-1}}$.
On smaller registers it is zero. We have a local orthogonal sum
\begin{equation}\label{eq:weyl-logical}
 D^\perp/D
   \simeq\bigoplus_{b_i<e}H_{b_i}
          \ \oplus\!\bigoplus_{b_i=e}H_{e-2},
 \qquad H_0=0 .
\end{equation}
Here $i$ indexes cyclic registers. On a largest register the quotient
is $pH_e/p^{e-1}H_e$, identified with $H_{e-2}$ by sending $v$ to
$pv$ in the quotient. The pairing agrees because both entries pick
up a factor $p$.

\begin{lemma}\label{lem:weyl-logical}
Any periodic Weyl lift of the rule induced on
\eqref{eq:weyl-logical} represents $[\alpha]$ in $G_d$.
\end{lemma}
\begin{proof}
The displayed powers of $X,Z$ commute, have order $p$, and give a
genuine representation $D(h)$ of $D$. We have
$\alpha(D(h))=\chi(h)D(Ah)$ for a character $\chi$ and an invertible
local $\F_p$-linear map $A$. Precompose with a periodic on-site Weyl
conjugation to remove $\chi$. Indeed the original shift and clock
supply arbitrary $p$th-root phases on the two powers independently.

On each largest register the $p^2$ joint eigenspaces have equal
dimension $p^{e-2}$, since all nonidentity products of the powers have
trace zero. Use the eigenvalues as two control coordinates and the
multiplicity as a residual register. In the joint $+1$ eigenspace use
the basis
\[
 |t\rangle_0=p^{-1/2}\sum_{j=0}^{p-1}
            |pt+p^{e-1}j\rangle,\qquad 0\le t<p^{e-2}.
\]
The restrictions of $X^p,Z^p$ are the standard shift and clock of
this residual register. Complete the bases periodically in other
sectors. All smaller registers remain residual.

On the controls alone use the linear Clifford rule $\gamma$ given by
\[
        Z(h)\longmapsto Z(Ah),\qquad
        X(w)\longmapsto X((A^{-1})^t w),
\]
where $t$ is the real-space transpose. This preserves all
commutation and power relations and has bounded spread in both
directions. Its class vanishes. Indeed $A$ is invertible over
$\F_p[t_1^{\pm1},\ldots,t_d^{\pm1}]$. After adding idle channels
to reach size at least three and removing a diagonal unit with the
same determinant, the determinant-one matrix is a product of
elementary matrices by Suslin's theorem as used in
\cite[\S II.B]{Haah3}. A Laurent shear splits into monomial
shears between distinct channels. Each is implemented on the
controls by additions of a scalar multiple of one register to a
translated register of the other channel, with the inverse transpose
action on the dual coordinates. These gates commute within a shear
and a bounded coloring makes their site supports disjoint in each
layer. A diagonal unit is a scalar times a monomial and gives an
on-site permutation and a shift. Shifts vanish in $G_d$ for $d\ge2$.

Now $\beta=\gamma^{-1}\alpha$ fixes the control clocks pointwise.
Their commutant is the control diagonal algebra tensored with the
residual system. The kernel of evaluation at zero is the ideal in
this commutant generated by the control clocks minus one. Indeed
this holds on every finite set of controls. Thus $\beta$ and
$\beta^{-1}$ descend, and the quotient maps have bounded spread
by lifting residual observables with identity on controls.
The control-only rule $\gamma$ acts trivially after evaluation,
so this quotient action is induced by $\alpha$. The original
words commuting with $D$ have exponents divisible by $p$ on each
largest register. The basis formula shows that their evaluations
give exactly the residual Weyl words up to phase with labels
\eqref{eq:weyl-logical}. We therefore obtain a periodic Weyl lift
$\bar\beta$ of the induced rule. Cancel its extension acting trivially
on the controls. The remaining automorphism satisfies
Lemma~\ref{lem:weyl-controls} and hence is a circuit. This proves
the claim, since changing the lift costs only on-site conjugations.
\end{proof}

\subsection{The reduction formula and the image}

\begin{proof}[Proof of Theorem~\ref{thm:weyl}]
In the chosen cyclic coordinates $V_{p,b}(T)$ is the diagonal
block from order-$p^b$ registers to the same order, reduced modulo
$p$. Compare these blocks before and after
Lemma~\ref{lem:weyl-logical}. All smaller diagonal blocks persist.
The largest block is reduced modulo $p^{e-2}$ when $e>2$, and
disappears for $e=2$. For $e>2$ it now shares exponent $e-2$ with
any pre-existing registers of that order. Both new off-diagonal
blocks between these two groups vanish modulo $p$. In the direction
from old exponent $e$ to old exponent $e-2$, the input was multiplied
by $p$. In the reverse direction the output in $H_e$ was divisible
by $p^2$ by its order, and we divide by only $p$ on the quotient.
Thus the new mod-$p$ block is precisely the direct sum of the two
previous mod-$p$ blocks, even in the presence of mixing.

It follows that the sum on the right of \eqref{eq:graded-reduction}
is unchanged. The left side is unchanged by the lemma. Induct on
the maximum exponent until only prime registers remain, when the
formula is immediate. Lemma~\ref{lem:weyl-period} gives the formula
and its finite support for the original system.

The forgetful maps from $C(d,p)$ are well defined since shifts
vanish, Clifford circuits are allowed, and changing cell size
preserves classes by Lemma~\ref{lem:block}. Periodization and
\eqref{eq:graded-reduction} prove surjectivity. For $d\ge2$
Haah's classification \cite[Theorem~1.1 and Table~1]{H} gives
\begin{equation}\label{eq:prime-source}
 C(d,p)\simeq
 \begin{cases}
 \Z/2 & p=2,\quad d\text{ odd},\\
 (\Z/2)^2 & p\equiv1\pmod4,\quad d\equiv3\pmod4,\\
 \Z/4 & p\equiv3\pmod4,\quad d\equiv3\pmod4,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
This proves the even-dimensional assertion.

In dimension three each graph pump giving $f$ or $x_{p,k}$ is
a translation-invariant prime Clifford automaton. The graph and
its complement are Weyl-spanned, so the label splitting in
Lemma~\ref{lem:weyl-period} applies to the pump. By
Theorem~\ref{thm:embedding} these classes realize two distinct
elements at the prime two and four at each odd prime, independently
across primes. This exhausts the respective source orders in
\eqref{eq:prime-source}, proving injectivity of the full direct sum.
\end{proof}

In particular $f$ agrees with the pump of the three-fermion algebra
of \cite[Fig.~1]{KLH3}. That periodic qubit Pauli algebra has a
Pauli-spanned commutant, as is seen by simultaneous conjugation by
its generators. Its pump is therefore in the image of $C(3,2)$.
The nontriviality theorem \cite[Theorem~1.1]{KLH3} applies here,
since \cite[Theorem~4.2]{KLH3} reduces a putative trivialization
with nonuniform site sizes to one with periodic site sizes. There
is only one nonzero element in the qubit image.

\begin{corollary}\label{cor:cl}
In dimension three
\[
 \langle s,u\rangle\cap C_3^{\rm W}=\langle f\rangle,\qquad
 \frac{\langle s,u\rangle+C_3^{\rm W}}{C_3^{\rm W}}
                     \simeq\Z/4\oplus\Z/2 .
\]
\end{corollary}
\begin{proof}
By Theorems~\ref{thm:embedding} and~\ref{thm:weyl} the odd
summands meet $\langle s,u\rangle$ trivially and the qubit summand
is generated by $f=4u$. Quotienting $\langle u\rangle\oplus
\langle s-u\rangle$ by this element gives the result. This completes the proof of Theorem~\ref{thm:image}.
\end{proof}

\section{A presentation by finite matrices}\label{sec:cert}

We return to arbitrary three-dimensional QCA. The purpose of this
section is to replace the quantifier over infinite systems in a
proposed relation by a search over finite matrix algebras. In fact
one can bound the geometry of the search independently of all
matrix sizes. The size of the stabilizing matrices remains unbounded.

\subsection{Symbols and certificates}

For $X\subseteq\Z^2$ write $M_q(X)$ for the algebraic tensor product
of $q$-by-$q$ matrix algebras over $X$. Unspecified sites always carry
the identity. Put $N=\{-1,0,1\}^2$. Write $\operatorname{Alg}^*$
for the unital $*$-algebra generated by the indicated sets.

\begin{definition}\label{def:symbol}
A \emph{symbol} $(q,B,C)$ consists of $q\ge1$ and unital
$*$-subalgebras $B,C\subseteq M_q(N)$. Write $B_z,C_z$ for their
translates by $z$. The two tests are
\begin{equation}\label{eq:symboltests}
 [B_0,C_z]=0 \quad(\|z\|_\infty\le2),\qquad
 M_q(\{0\})\subseteq\operatorname{span}\{bc:b\in B_0,\ c\in C_0\}.
\end{equation}
The plane algebras generated by all translates of $B,C$ will be
denoted by $\mathcal B,\mathcal C$, respectively.
\end{definition}

Two translates of $B$ need not commute. This freedom allows the
symbols to describe nontrivial factors. For positive integers $k,u,v$
use blocks $Q_i=ki+\{0,\ldots,k-1\}^2$ and adjoin an independent
matrix factor $M_u(i)$ per block. Define
\[
 P_i=\operatorname{Alg}^*(B_z\ (z\in Q_i),\,M_u(i)),\qquad
 P[J]=\operatorname{Alg}^*(P_i:i\in J).
\]
A \emph{certificate} is a unital matrix algebra $D\simeq M_v$
inside $P[N]$ such that its block translates $D_j$ satisfy
\begin{equation}\label{eq:cert}
 [D_0,D_j]=0\quad(0<\|j\|_\infty\le4),\qquad
 P_0\subseteq\operatorname{Alg}^*(D_j:j\in N).
\end{equation}
These are tests in finite-dimensional algebras.

\begin{theorem}\label{thm:cert}
The abelian group $G_3$ has a presentation with one generator for
each symbol. It represents the pump of $\mathcal B$. The relations are
\begin{enumerate}
\item add symbols by tensoring their corresponding algebras site by
site and multiplying the cell sizes,
\item take the negative by exchanging $B,C$,
\item set a symbol to zero if it admits a certificate
\eqref{eq:cert} for some $k,u,v$.
\end{enumerate}
In the last relation one may fix a single positive block length
$k=k_0$ for all symbols.
\end{theorem}

\subsection{Local reconstruction and representatives}

The tests \eqref{eq:symboltests} imply that multiplication
$\mathcal B\otimes\mathcal C\to M_q(\Z^2)$ is bijective with inverse
of spread at most one. Indeed disjoint supports imply the remaining
commutations. The site test gives surjectivity with the stated bound
by multiplying decompositions over any finite set. On every square
torus of side at least five these arguments still apply, since
overlapping neighborhoods lift to translates on the plane. Two
commuting unital $*$-algebras generating a full matrix algebra have
scalar centers, hence are full matrix factors. Their tensor product
acts faithfully by simplicity. Any finite relation in the kernel on
the plane involves words in a finite set of generators. On a sufficiently
large torus their supports, including the supports used in their
expressions, embed without identifications, preserving linear
independence within each factor. Torus injectivity proves plane
injectivity.

A useful stronger statement is
\begin{equation}\label{eq:siteproj}
 \mathcal B\cap M_q(X)\ \subseteq\
              \operatorname{Alg}^*(B_z:z\in X).
\end{equation}
Decompose an element site by site and apply the identity on
$\mathcal B$ and a normalized trace on $\mathcal C$ after inverse
multiplication. The same argument works on the torus, with the
roles interchanged, and after adjoining on-site matrix factors.

By Lemma~\ref{lem:period} every class has a periodic representative.
Cutting such a representative gives a periodic planar factorization.

Apply Lemma~\ref{lem:block} to each tangential coordinate of a pump,
which has the effect of grouping its planar factorization. In cells of a sufficiently
large common period multiple, the reconstruction spread is at most
one. Intersect each plane factor with the algebra of $N$ to obtain
$B,C$. These satisfy \eqref{eq:symboltests} and generate the given
factors under translation by the proof of \eqref{eq:siteproj}.

To obtain a symbol from local rules, one only needs operations on
finite sets. For a collar observable apply the inverse rule, expand
in simple tensors across the input cut, apply the rule to each side
and take partial traces on the two deep output regions. These traces
retain coefficients in the boundary factors since each image
half-space contains its deep full matrix algebra. This computes the
inverse multiplication on the collar. Its spread along the cut is
at most twice the original spread. Shifting either way on one
factor gives the forward and inverse rules of the pump. Iterate this
finite calculation for the successive cuts, choosing widths using
the spread bounds. For the final site test one may use the two
algebras generated by the factor coefficients in decompositions of
a site basis, since \eqref{eq:siteproj} still applies. In particular
a known spread bound and an oracle for the local tables in both
directions suffice, with only finitely many queries. Algebraic
entries give algebraic symbols.

\subsection{Uniform geometry for a trivialization}

We give the geometric argument in detail since bounding the
stabilizing dimensions would change the problem. We use the maximum metric.

\begin{lemma}\label{lem:uniformtriv}
If $\mathcal B$ comes from a zero symbol, it has a stable
trivialization whose spread in both directions is bounded by an
absolute constant.
\end{lemma}
\begin{proof}
Compress only the nonnegative half of one planar coordinate by
$j\mapsto\lfloor j/s\rfloor$ there, keeping $j<0$ fixed.
Tensor together registers in each fiber. This map has finite
fibers and does not increase distances. The compressed factors
$\mathcal B',\mathcal C'$ have the same reconstruction bound one,
and their pump $\beta$ and the original pump $\alpha$ have spread
at most one in both directions.

On the unchanged half far from the interface the two systems and
their rules agree. On their stacked system form the product of the
swaps at corresponding unchanged sites and their conjugates by
$\alpha\otimes\id$, in the order giving the doubled inverse
construction. This circuit agrees with $\alpha\otimes\beta^{-1}$
sufficiently far in the unchanged half. Indeed each local conjugated
swap has range one about its center, and the full doubled inverse
formula holds there since the input, output and inverse rules agree
on that neighborhood with a fixed buffer. A bounded coloring gives
absolute depth and diameter bounds. Dividing out the circuit leaves
a rule of absolutely bounded spread supported in the other half up
to a fixed enlargement. Lemma~\ref{lem:halfspacecancel} now gives
a stable circuit for $\alpha\otimes\beta^{-1}$ with absolute
geometric bounds.

Cut this circuit in the pump direction. In each layer separate gates
crossing the cut from those internal to the two sides. Move the
internal gates to the input end, conjugating each family of crossing
gates through at most the depth of the circuit. Each conjugated
family consists of commuting gates of bounded diameter centered
within a bounded collar. This again gives absolute bounds after
coloring. Thus the image of the lower half-space is obtained by
a bounded-spread collar circuit applied to the original half-space.
Discarding the deep interior identifies its boundary factor with
a full matrix system by an isomorphism of absolutely bounded
transverse spread in both directions.

For the positive pump the excess in the first upper layer is
$\mathcal B$. For the inverse pump the last lower layer retains
$\mathcal C'$. The other complete layers and stabilizing registers
are ordinary matrix factors. Consequently this cut gives a stable
trivialization of $\mathcal B\otimes\mathcal C'$ with absolute
spread bounds. Tensor with $\mathcal B'$ and use the multiplication
isomorphism for $\mathcal C'\otimes\mathcal B'$ to obtain a stable
local isomorphism between $\mathcal B$ and $\mathcal B'$ with
absolute bounds.

Repeat on the negative half, using $\lfloor j/s\rfloor$ for $j<0$
and fixing $j\ge0$, and then on the two halves of the second
coordinate. At each step the pump still has range at most one.
Composition of these stable comparisons uses tensoring with the
other stabilizations, which costs no spread. The net result compares
the original factor with its full $s$-by-$s$ regrouping. Choose $s$
larger than the spread in both directions of any given stable
trivialization of $\mathcal B$. Regroup that trivialization on
source and target. It now has spread at most one. Composing with
the four comparisons proves the result.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:cert}]
If \eqref{eq:cert} holds, $D_i$ is supported in blocks at distance
at most two from $i$. Thus all distinct translates commute. They
generate $\mathcal B$ with the block ancillas by the two inclusions
in the certificate. Their tensor product acts faithfully since
every finite subproduct is simple. The forward map has finite spread
by the support bound, and \eqref{eq:siteproj} followed by
\eqref{eq:cert} gives inverse locality. This proves vanishing.

Conversely use Lemma~\ref{lem:uniformtriv} and the ungraded
periodization in \cite[Theorem~4.66 and the paragraph following
its proof]{KLH2}. We specify what is needed from the proof of
that theorem. The statement gives periodic site assignments.
The construction places a trivialization of spread at most $\ell$
on the interior of a square torus and factors the remainder near
its one-dimensional skeleton by \cite[Proposition~4.65]{KLH2}.
It chooses the torus side and the resulting spread bound in terms
of $\ell$ and the reconstruction bound alone. The final step pulls
the matrix factors back along the universal covering, so the
\emph{map} can also be chosen periodic. In the ungraded case
all auxiliary factors are ordinary matrices. The hypotheses hold
here by translation of the neighborhood generators and the uniform
bounds just proved. Therefore both a period and both spreads admit
absolute upper bounds. One can take a common multiple of all
possible periods up to this bound, enlarged by a further multiple
to exceed the spread plus the generator radius.

Use that common block side $k_0$. Collect the source ancillas of
the trivialization into a matrix of size $u$ per block and its
target registers into one of size $v$. The preimages $D_i$ of the
target factors are translates supported on adjacent blocks, hence
belong to $P[i+N]$ by \eqref{eq:siteproj}. The images of the
generators of $P_0$ lie in the adjacent target blocks, proving
\eqref{eq:cert}. Finally the stacking and inverse relations reduce
every candidate relation to one symbol. This proves completeness.
\end{proof}

\subsection{Consequences for algebraic entries}

For fixed $k,u,v$, compute finite generated algebras by closing
spans under multiplication and adjoints until dimensions stabilize.
Specify $D$ by unknown matrix units in $P[N]$. The matrix unit
relations, unit, adjoints and commutations are polynomial conditions
on real and imaginary parts. Products of one matrix unit from each
of the nine $D_j$ in \eqref{eq:cert} span their generated algebra,
so the inclusion is also polynomial using auxiliary coefficients.
For algebraic input the decision procedure for real closed fields
settles each fixed test. Enumerating triples semidecides equality
without needing a numerical value for $k_0$.

There is only one independent unbounded size at fixed $k$.
Indeed Corollary~\ref{cor:tor-dim} below shows that $u$ determines $v$.
Enlarging $u$ by an integer multiple preserves feasibility by
tensoring with idle registers. No bound on $u$ is proved.

The subgroup $H_{\rm alg}$ of classes represented by algebraic symbols
is pure in $G_3$. In fact any finite system of integer linear equations
over $H_{\rm alg}$ soluble in $G_3$ is soluble in $H_{\rm alg}$.
Fix the matrix and subspace dimensions for a chosen tuple of solutions
and finite certificates for its relations. Parametrize each unknown
subspace by a basis, testing linear independence by minors. Closure,
the symbol tests and all certificate relations are semialgebraic.
Word lengths for generating spans can be bounded by the ambient
vector-space dimensions, since stabilization of the span of words
of consecutive lengths up to a given bound implies stabilization
thereafter. Transfer to the real algebraic numbers gives a tuple
of algebraic solutions. In particular
$H_{\rm alg}\cap nG_3=nH_{\rm alg}$ for $n>0$.
This proves neither that all classes are algebraic nor that
inequality is decidable.

\subsection{A terminating index computation}

\begin{theorem}\label{thm:algindex}
For a symbol $(q,B,C)$,
\[
 I([\operatorname{pump}(\mathcal B)])\in
           \langle [p]:p\text{ prime},\ p\mid q\rangle .
\]
This index is computable for algebraic symbol entries. At fixed
$q,\dim B,\dim C$ it is locally constant on the space of symbols
in the product of Grassmannians.
\end{theorem}

\begin{proof}
Let $\tau$ be the full exchange of the $\mathcal B$ factors on
two copies, of site size $Q=q^2$. It has spread $r=1$ by
\eqref{eq:symboltests}. We keep $r$ in the bounds to show how the
construction depends on the spread. The goal is a horizontally
periodic truncation on these same spins. Denote full row algebras
by $M(\cdot)$. On the plane and on a horizontal circle of large
circumference $L$ times the infinite vertical axis we have
\begin{align*}
 \tau(M(y<r))&=M(y<0)\otimes D,\\
 \tau(M(y\ge r))&=D'\otimes M(y\ge2r),
\end{align*}
where $D,D'$ are complementary factors on $0\le y<2r$.
Indeed all bounded generator relations and the involution identity
descend to a sufficiently large cylinder. Slice off deep rows on
each side as for the boundary construction. The reconstruction
on the strip has horizontal spread at most $2r$.

Write $D_L$ for the finite first factor on the cylinder, of matrix
size $d$. Apply $\tau$ to the first identity again, using vertical
translation. With $T_{-r}$ the shift down by $r$ rows we get
\[
 M(y<r)=M(y<-r)\otimes T_{-r}(D_L)\otimes\tau(D_L).
\]
All products are faithful since the inputs are independent.
Taking the commutant of $M(y<-r)$ inside the left side gives
$d^2=Q^{2rL}$.

Group strip columns into sites. On the horizontal circle,
\cite[Proposition~4.65, ungraded case]{KLH2} gives matrix factors
$M_{d_x}$ generating $D_L$, each supported within distance $s=O(r)$
of its assigned site $x$, with absolute constants. Indeed the
circle divided into four long arcs satisfies the coarseness
conditions of \cite[Definition~4.62]{KLH2} for the required
multiple of $2r$ once $L$ is sufficiently large. Choose $L$ also
larger than $100(s+r)$.

Lift the factors periodically to the line. For detail, both strip
algebras are generated by matrix coefficients of images of
single-site observables from their respective input halves, sliced
on the deep rows. Each coefficient belongs to the corresponding
factor since the full deep algebra is contained in that image.
Products of the expansions prove generation. The local generators
on the circle and line thus coincide on small intervals. The lifted
matrix factors commute with each other at distinct sites and with
all generators of $D'$, so they lie in $D$. Every local generator
of $D_L$ commutes with matrix factors farther than $s$ from its
support. It therefore belongs to the product of just the nearby
factors, by finite matrix factorization. This identity lifts within
an injective interval, so the lifted factors generate $D$.
Faithfulness follows on each finite product by simplicity.

Since $\prod_{x\bmod L}d_x=d=Q^{rL}$, identify the full input band
$0\le y<r$ over each period with the corresponding product of lifted
matrix factors. Repeat this identification periodically. Use the
identity below the band and $\tau$ above it. The two tensor
decompositions give an automorphism $t$ of spread $O(L)$, with the
same bound for its inverse by the commutant criterion on full spin
systems. This is a truncation, and translating vertically gives
the uniform bounds for other heights. Its square is the identity
outside $0\le y<2r$. Every cell size after grouping strip columns
into nearest-neighbor form is a power of $Q$. The numerator and
denominator of the index thus contain only primes dividing $q$
by \cite[Theorem~9]{GNVW}.

For algebraic input compute $\tau$ by finite linear algebra.
Enumerate periods and spread bounds for $t,t^{-1}$. Prescribe $t$
off the input band as above and $t^{-1}$ to be the identity below
zero and $\tau$ at $y\ge2r$. For the remaining sites in one period
use unknown images of matrix units. Impose the unital $*$-relations,
commutation for overlapping neighborhoods of distinct sites and both
inverse identities. These are finite real polynomial tests, since
far from the band all identities are automatic. A solution exists
for some pair of bounds, so real closed field decision and sampling
give algebraic tables. Compute support algebras for $t^2$ by taking
matrix coefficients and closing spans. Their sizes give the rational
index by \cite[Eqs.~(23)--(29)]{GNVW}, up to inversion of convention.

Finally the swap table is continuous on the indicated stratum.
Choose local continuous bases and solve the site decomposition
using injectivity of multiplication. The construction gives common
period and range bounds for all truncations needed on this stratum.
Along a convergent sequence of symbols choose such truncations.
The finitely many unknown matrix images are norm bounded by one,
so a subsequence of tables, including inverse tables, converges to
a valid truncation of the limiting exchange. Block uniformly to
nearest-neighbor form. The two support algebra dimensions for one
input pair are lower semicontinuous ranks of finite spans of words
in matrix coefficients. Their product is fixed by the support algebra
identities of \cite[Eqs.~(23)--(28)]{GNVW}, hence both are eventually
equal to their limiting values. Applying this argument to any putative
sequence of differing square classes proves local constancy.
\end{proof}

\section{Equivariant factorization on finite tori}\label{sec:tori}

Fix a radius-one symbol $(q,B,C)$ as in Definition~\ref{def:symbol}.
Let $\Gamma=\Z^2/\Lambda$ be a finite torus, possibly skew. Call it
\emph{admissible} if every nonzero vector of $\Lambda$ has maximum
norm greater than four. Denote the two algebras generated by the
translates of $B,C$ on this torus by $\mathcal B_\Gamma,\mathcal C_\Gamma$.
Overlapping radius-one neighborhoods lift together, so the two
symbol tests hold on $\Gamma$. The algebras commute and generate
$M_q(\Gamma)$. Each has scalar center and hence is a full matrix
algebra. Multiplication is an isomorphism by simplicity of the tensor
product. Write $T_g$ for translation by $g\in\Gamma$.

\begin{theorem}\label{thm:torus}
There is an integer $h\mid q$, independent of the admissible torus,
such that as $*$-algebras with translation action
\[
 \mathcal B_\Gamma\simeq M_h(\Gamma),\qquad
 \mathcal C_\Gamma\simeq M_{q/h}(\Gamma).
\]
The two identifications can be made simultaneously by a unitary
intertwining the physical translations with the usual permutations
of tensor factors.
\end{theorem}

The positions of local observables are essential here. The theorem
identifies the global algebras with their symmetry actions even for
a nonzero planar class. We will show that in this case every
tensor decomposition on a square torus has range growing at least
linearly with the side length, even after stabilization.

\subsection{Traces on cyclic covers}

Use $\operatorname{Tr}$ for the ordinary trace on the space specified
by its argument, and $\operatorname{tr}$ for the normalized matrix trace.
Let $E$ denote the orthogonal projection onto $\mathcal B_\Gamma$ for
the inner product $\operatorname{tr}(a^*b)$. It is partial trace over
$\mathcal C_\Gamma$ followed by inclusion. Thus
\[
 a_\Gamma(g)=\operatorname{Tr}(T_g E)
            =\operatorname{Tr}(T_g|_{\mathcal B_\Gamma})
            =|\operatorname{Tr}U_g|^2 ,
\]
where $U_g$ implements the automorphism of the matrix factor on
its defining Hilbert space. Use primes for analogous quantities
of the complement. Since an on-site product basis is permuted by $T_g$,
\begin{equation}\label{eq:torprod}
 a_\Gamma(g)a'_\Gamma(g)=q^{2|\Gamma|/\operatorname{ord}(g)} .
\end{equation}
In particular both traces are strictly positive.

For independent $u,w\in\Z^2$ put
\[
 b=|\det(u,w)|,\qquad
 \Gamma_n=\Z^2/(\Z u+\Z n w).
\]
Then $|\Gamma_n|=bn$ and $w$ has order $n$ there. Say $s$ is admissible
if $\Gamma_s$ is. All multiples of $s$ are then admissible.

\begin{lemma}\label{lem:transfer}
For a fixed admissible $s$ and fixed $v\in\Z^2$, there is a finite
complex matrix $M$ such that
\[
                  a_{\Gamma_{sj}}(v)=\operatorname{Tr}(M^j)
                       \qquad (j\ge1).
\]
The same holds for the complement.
\end{lemma}

\begin{proof}
Choose an orthonormal on-site operator basis. For each element $e$
write $e=\sum_l b_l c_l$ at the origin by the second symbol test.
The map $e\mapsto\sum_l b_l\otimes c_l$ and its translates give
inverse multiplication with the two factors embedded in separate
physical copies. Multiply these images for the input basis tensor,
then take normalized trace on the second copy to obtain $E$.
Taking the inner product of the translated result with the input
and summing over the input basis computes $\operatorname{Tr}(T_v E)$.

Here are details of the passage from this sum to a single matrix.
On $\Z^2/\Z u$ choose representatives for $\Gamma_s$, repeated by
$sw$, and give each representative its own color, repeated with the
same period. The neighborhoods of distinct sites of a color are
disjoint on every cover. Multiply in a fixed color order. This is
legitimate because the full images commute, even if individual
summands do not. Expand each doubled image in tensors of single-site
matrices. Record at each input site its basis label and expansion
index. Each output site multiplies its incident matrices in color
order and traces out the second copy. The first copy is paired with
the input basis label displaced by $v$. The trace is thus a sum of
products of fixed finite arrays repeated once per block of $s$ sheets.

Each shared index joins only blocks of fixed relative displacement
on the infinite cylinder. For an index used several times, impose
equality of the copies by a local array. Pass each index crossing
several blocks through separate identity matrices at the intermediate
blocks. Contract the internal indices of one block, leaving the lists
at its left and right ends as the two indices of $M$. The cyclic
contraction on $j$ blocks is $\operatorname{Tr}(M^j)$. This includes
$j=1$, since an index passing around the ring several times still
imposes precisely the same equality. The construction does not
require $\Gamma_1$ to be admissible.
\end{proof}

We will repeatedly use the following observation. The power traces
of a finite matrix are sums of $\lambda^j$ over its nonzero eigenvalues
with algebraic multiplicity. For distinct nonzero $\lambda$ these
sequences are linearly independent by the Vandermonde determinant.
Consequently if the product of two power traces is $c\,a^j$ with
$ca\ne0$, the tensor product has only the nonzero eigenvalue $a$,
of multiplicity $c$. Each matrix has a single distinct nonzero
eigenvalue. More generally, if the product is nonvanishing and
periodic of period $P$, every nonzero eigenvalue of the tensor
product has $P$th power one, by subtracting the traces at $j+P$ and
$j$. Thus the nonzero eigenvalues of the first matrix all have the
same $P$th power, by fixing any nonzero eigenvalue of the second.

\begin{lemma}\label{lem:tor-dim}
There is an integer $h\mid q$ such that the matrix size
$D_\Gamma$ of $\mathcal B_\Gamma$ is $h^{|\Gamma|}$ on every
admissible torus.
\end{lemma}
\begin{proof}
Take $v=0$ in Lemma~\ref{lem:transfer}. By \eqref{eq:torprod}
the product of the two power traces is $(q^{2bs})^j$. Both
multiplicities are one, so
$D_{\Gamma_{sj}}^2=(D_{\Gamma_s}^2)^j$. Every finite cover of an
admissible torus is obtained by two such cyclic covers in succession,
by Smith normal form for a sublattice of $\Lambda$. Comparing any
two lattices on their intersection proves that $D_\Gamma^{1/|\Gamma|}$
has a common value $h$. The square tori of sides five and six show
that $h^{25}$ and $h^{36}$ are integers. B\'ezout's identity makes
$h$ rational and hence integral. The same reasoning applies to $q/h$.
\end{proof}

\begin{corollary}\label{cor:tor-dim}
The target size in \eqref{eq:cert} is $v=u h^{k^2}$.
A symbol of prime cell size $q$ has zero class.
For fixed $q,\dim B,\dim C$, the integer $h$ is locally constant
on the symbol space with the Grassmannian topology.
\end{corollary}
\begin{proof}
Descend the certificate to the torus of ten by ten blocks.
Each $D_i$ is supported within two blocks of its center, so the
commutations and generation identities descend. Comparing matrix
sizes gives $v^{100}=u^{100}h^{100k^2}$. If $q$ is prime, one
torus factor is scalar, hence its local generating algebra is scalar
by faithful embedding of a radius-one box. The other factor is the
full spin algebra. Finally, on the fixed torus of side five choose
local continuous bases of $B,C$. Their pairwise products are
independent by injectivity of multiplication. The single-site
decompositions in the proof of Lemma~\ref{lem:transfer} can therefore
be chosen continuously by solving a full-column-rank linear system.
The integer $\operatorname{Tr}E=h^{50}$ varies continuously.
\end{proof}

\subsection{The operator-space character}

Fix $g\ne0$ of order $s$ in an admissible $\Gamma$. We can choose
$u,w$ so that $\Gamma_s=\Gamma$ and $w$ represents $g$. Indeed
the preimage $\Lambda'$ of $\langle g\rangle$ carries a map to
$\Z/s$ sending $g$ to one and having kernel $\Lambda$. In a Smith
basis of $\Lambda'$ the map has entries $(0,a)$ with $(a,s)=1$.
It lifts to the primitive integer row $(s,a)$. Take $u$ generating
its kernel and $w$ mapping to one. All sufficiently large $n$ are
admissible, since no nonzero vector of norm at most four in $\Lambda'$
is annihilated by this row and only finitely many need to be considered.

\begin{lemma}\label{lem:tor-character}
On every admissible torus,
\[
                    a_\Gamma(g)=h^{2|\Gamma|/\operatorname{ord}(g)} .
\]
\end{lemma}
\begin{proof}
The identity case follows from Lemma~\ref{lem:tor-dim}. In the
family just chosen write $a_n=a_{\Gamma_n}(w)$. Then $a_na'_n=q^{2b}$.
For any admissible $t$, Lemma~\ref{lem:transfer} and the power-trace
observation give $a_{tj}=m_t\lambda_t^j$ with $m_t$ a positive
integer and $\lambda_t>0$. Comparison at a common multiple of two
admissible integers and at twice that multiple gives
\[
              a_n=m\lambda^n,\qquad a'_n=m'\lambda^{-n}
\]
on all admissible $n$, for fixed $m,m'\in\Z_{>0}$ and $\lambda>0$.
Both traces are algebraic integers in $\Q(\zeta_n)$ since the
translation has order $n$, where $\zeta_n=\exp(2\pi i/n)$.
For consecutive sufficiently large $n,n+1$ we have
\[
 R=\lambda^{n(n+1)}
       =(a_n/m)^{n+1}=(a_{n+1}/m)^n
       \in\Q(\zeta_n)\cap\Q(\zeta_{n+1})=\Q .
\]
The last equality follows from multiplicativity of cyclotomic degrees
for coprime orders. For every $j\ge1$, $mR^j$ and $m'R^{-j}$ are
rational algebraic integers by using $jn(n+1)$ sheets. Prime
valuations force $R=1$.

On a large prime number $\ell$ of sheets, the rational trace $m$
forces equal multiplicities of all nonidentity $\ell$th roots of
unity, by the minimal polynomial of $\zeta_\ell$. Thus
$m\equiv\dim_{\mathbb C}\mathcal B_{\Gamma_\ell}
=h^{2b\ell}\equiv h^{2b}\pmod\ell$. Varying $\ell$ gives $m=h^{2b}$.
\end{proof}

The implementing unitaries $U_g$ can now be chosen to form a genuine
representation. Indeed $U_t U_g U_t^*$ is a scalar multiple of $U_g$,
and $\operatorname{Tr} U_g\ne0$ forces this scalar to be one. Choose
generators for a cyclic decomposition of $\Gamma$ and rephase the
corresponding commuting lifts to have the prescribed powers equal
to one. For such a representation write
\[
 \chi(g)=\operatorname{Tr}U_g,\qquad
 \eta(g)=\chi(g)/|\chi(g)| .
\]
The absolute values of $\chi$ agree with the ordinary tensor
permutation character. We next control the phases.

\subsection{Products of characters}

For any fixed list of vectors $v_1,\ldots,v_t$ with sum zero on
the cylinder $\Z^2/\Z u$, the product
$\prod_i\chi_{\Gamma_{sj}}(v_i)$ is a power trace in $j$ for each
admissible $s$. In particular it is independent of the choice of
linear lifts. To prove this, on one torus write $D=D_\Gamma$ and put
\[
 K_g=\frac1D\sum_i T_g(E(e_i))E(e_i)^*
          =\overline{\chi(g)}\,U_g
\]
for any physical orthonormal operator basis in normalized trace.
The sum is basis independent. In a basis adapted to the projection
only the matrix units of the first factor scaled by $\sqrt D$
survive, and $\sum_{i,j} e_{ij}W e_{ji}=(\operatorname{Tr}W)1$
gives the last equality. Thus
\[
 \operatorname{tr}(K_{v_1}^*\cdots K_{v_t}^*)=\prod_i\chi(v_i).
\]
Expand each $K$ using a product basis. In each pair of occurrences
of $E$ share the input basis label and sum independently over the
two local expansions. The adjoint reverses the order of multiplication
at each site and conjugates the coefficients. Multiply the resulting
on-site matrices in the indicated order and take normalized traces.
The same block construction as in Lemma~\ref{lem:transfer} applies,
since the displacements are fixed and $D^{-t}$ contributes the constant
$h^{-bst}$ per block. The construction also gives a power trace for
$D\operatorname{tr}((K_w^*)^m)$ at fixed $m\ge1$, using $h^{bs(1-m)}$
per block.

\begin{lemma}\label{lem:tor-cyclic}
For all $g\in\Gamma$ and $m\ge1$ one has $\eta(mg)=\eta(g)^m$.
\end{lemma}
\begin{proof}
Take the family $\Gamma_n$ representing $g\ne0$ by $w$ on $s$ sheets.
Fix $m$ and write $U_n=U_w$ on $\Gamma_n$. The last power trace is
\[
 f(n)=(\operatorname{Tr}U_n)^m\operatorname{Tr}(U_n^{-m}).
\]
Indeed $K_w^*=\chi(w)U_w^*$. By Lemma~\ref{lem:tor-character}
and cancellation of any scalar in the implementer for the full
physical translation,
\[
 |f(n)|=h^{b(m+\gcd(n,m))},\qquad
 f(n)f'(n)=q^{b(m+\gcd(n,m))}.
\]
On $n=sj$ the product has period $P=m/\gcd(s,m)$ in $j$.
By the power-trace observation, the nonzero eigenvalues in the
transfer for $f$ have the same $P$th power $\lambda$. Hence
\[
 f(s(j+P))=\lambda f(sj),\qquad f(sPj)=c\lambda^j
\]
where $c$ counts the nonzero eigenvalues with multiplicity.
The number $\lambda=f(sP)/c$ is algebraic. The numbers $c\lambda^j$
are algebraic integers of bounded degree, and every conjugate has
the same absolute value $h^{2bm}$. In fact a cyclotomic automorphism
replaces $w$ in both traces by a power coprime to its order, preserving
both orders in Lemma~\ref{lem:tor-character}. The monic minimal
polynomials have bounded integer coefficients, so only finitely
many values occur. Thus $\lambda$ is a root of unity and $f(sj)$
is periodic in $j$, say of period $J$.

For all sufficiently large $L$, translation by $Lw$ on
$\mathcal B_{\Gamma_{sL}}$ is conjugate to cyclic permutation of
$s$ factors of size $h^{bL}$. To see this, regard the cylinder
modulo $u$ as a chain of $b$-site cells repeated along $w$.
The symbol decomposition has fixed chain spread, independent of
$L$. Apply the ungraded part of \cite[Proposition~4.65]{KLH2}
to $\mathcal B_{\Gamma_L}$ on the length-$L$ circle, subdivided
into a fixed number of long arcs. It gives matrix factors supported
in intervals of uniformly bounded length. Lift them to each of the
$s$ periods of the longer circle with the same matrix units.
Overlapping supports lift in a common short interval. Hence all
commutations hold, including with the generators of the complementary
factor. The lifted factors belong to $\mathcal B_{\Gamma_{sL}}$,
and their product is faithful by simplicity. Its size is
$(h^{bL})^s$, the full size by Lemma~\ref{lem:tor-dim}. Translation
by $Lw$ permutes the periods as claimed.

Take arbitrarily large primes $\ell\equiv1\pmod{Js}$. For any modulus
$r>1$ such primes are obtained by evaluating the $r$th cyclotomic
polynomial at a sufficiently large multiple of $r$ and of any
prescribed finite list of primes. The constant term is one. Modulo
any prime divisor of that value the argument has order $r$ by
separability of $X^r-1$. The case $r=1$ is immediate.
By periodicity and the Frobenius congruence on sums of eigenvalues,
in $\Z[\zeta_{s\ell}]$ we obtain
\begin{align*}
 f(s)&\equiv f(s)^\ell=f(s\ell)^\ell
 \equiv (\operatorname{Tr} U_{s\ell}^{\ell})^m
                  \operatorname{Tr}(U_{s\ell}^{-m\ell})\\
 &=h^{b\ell(m+\gcd(s,m))}
 \equiv h^{b(m+\gcd(s,m))}\pmod\ell .
\end{align*}
The first congruence uses $f(s)\in\Z[\zeta_s]$ and $\ell\equiv1\pmod s$.
The second line uses the cyclic permutation just proved, whose
implementing phase cancels. Dividing the difference of the two
ends by $\ell$ gives an algebraic integer in the fixed field
$\Q(\zeta_s)$. Its norm shows that the congruence at infinitely
many primes forces equality. In particular $f(s)$ is positive,
as required.
\end{proof}

\subsection{Compatibility of two directions}

\begin{proof}[Proof of Theorem~\ref{thm:torus}]
It remains to show that $\eta$ is a character. Elements of coprime
orders lie in the cyclic group generated by their sum, so
Lemma~\ref{lem:tor-cyclic} gives multiplicativity for such pairs.
Use a Smith basis $e_1,e_2$ of $\Z^2$ with torus relations
$N_1 e_1,N_2 e_2$. It suffices to check a pair $g,t$ in the
two different coordinate groups with nontrivial orders $k,m$
powers of the same prime. Indeed this gives multiplicativity on
each primary subgroup by writing every element as the sum of its
two cyclic components. Interchange coordinates to arrange $m\mid k$.
We may assume $g=a e_1$, $a=N_1/k$, by multiplying both elements
by a common unit modulo $k$. The cyclic result allows us to undo
this operation on all three phases.

Use $\Gamma_n$ with $u=N_2e_2$, $w=a e_1$ and $b=aN_2$.
The given torus has $n=k$. On each admissible torus $g$ has order
$n$ and $t$ order $m$. Put
\[
 P(n)=h^{-bn/m}\chi(g)\chi(t)\overline{\chi(g+t)}.
\]
By the transfer for three vectors summing to zero, $P(sj)$ is
a power trace in $j$ for every admissible $s$, since the scalar
normalization only rescales the matrix. The orders give
\[
 |P(n)|=h^{b(1+\gcd(n,m)/m)},\qquad
 P(n)P'(n)=q^{b(1+\gcd(n,m)/m)} .
\]
For the latter equality the full physical lifts can differ from
the permutation representation by a character, which cancels.

Take any sufficiently large $s$ coprime to $m$. The product on
$n=sj$ has period $m$ in $j$, so $P(s(j+m))=\mu P(sj)$ where
$\mu$ is the common $m$th power of the nonzero transfer eigenvalues.
At $j=1,1+m$ the orders are coprime and thus both values are positive
with the same magnitude. Hence $\mu=1$, and $P(sj)>0$ whenever
$m\mid j$, being the number of nonzero eigenvalues with multiplicity.

Now take $s=k$. The product on $n=kj$ is constant, whence
$P(kj)=c\nu^j$ for $c$ a positive integer and $\nu\ne0$.
For every sufficiently large $j$ coprime to $m$, the previous
paragraph with initial sheet number $j$ and multiple $k$ gives
$P(kj)>0$. Using $j$ and $j+m$, which are coprime, shows $\nu>0$.
Thus $P(k)>0$, proving $\eta(g+t)=\eta(g)\eta(t)$.

Rephase $U_g$ by $\eta(g)^{-1}$. The resulting genuine unitary
representation has character $h^{|\Gamma|/\operatorname{ord}(g)}$,
that of the ordinary permutation of the spin tensor factors.
Equality of finite group characters gives a unitary intertwiner.
Apply this construction also to the complement. The combined
identification gives the claimed simultaneous split, since the
physical lift can differ from the product of the rephased lifts
only by scalars and both have the same nonzero traces.
\end{proof}

\subsection{The range of a local decomposition}

On the square torus of side $L\ge5$ choose an arbitrary ancillary
matrix algebra $E_z$ at each site and put
$E=\bigotimes_{z\in\Gamma} E_z$. Define $r_L$ as the least integer
$r\ge0$, over
all such choices, for which $\mathcal B_\Gamma\otimes E$ is generated
by mutually commuting unital full matrix factors $D_z$ supported
in the radius-$r$ square at $z$. Scalar factors are allowed. One
factor at one site can contain the whole algebra if
$r=\lfloor L/2\rfloor$. No equivariance is required.

\begin{theorem}\label{thm:dichotomy}
If $[\mathcal B]=0$ then $\sup_{L\ge5}r_L<\infty$. If
$[\mathcal B]\ne0$ then $4r_L+2\ge L$ for every $L\ge5$.
\end{theorem}
\begin{proof}
Suppose $4r+2<L$ for some decomposition. Lift the factors $D_z$
and ancillas periodically to the plane. Overlapping pairs fit
in a box of side at most $4r+1$, so commutation lifts. The factors
also commute with every local generator of $\mathcal C$, because
each overlapping pair of supports fits in a box of side at most
$2r+3$ for a factor and a radius-one generator. Thus they lie in the
stabilized first factor and all finite tensor products are faithful
by simplicity.

On the torus each element of $B_z$ or $E_z$ commutes with the
$D$ factors centered farther than $r+1$ from $z$. By matrix
factorization it belongs to the product of the others. This
expression fits inside radius $2r+1$ about $z$ and therefore
lifts. It proves generation on the plane. Moreover a first-factor
observable on any finite set $X$ is generated by $B_z$ with
$z\in X$, by single-site decomposition and projection off the
complement. This gives inverse locality on arbitrary supports,
hence a stable trivialization.

Conversely fix a trivialization of the plane with spread bounded
by $R$ in both directions, taking $R\ge2$. We detail the finite-torus
step of \cite[proof of Theorem~4.66 and the ungraded variant]{KLH2}
because a single periodic certificate alone would cover only
multiples of its period. Restrict the stabilizing spins to an
$L\times L$ fundamental square. Transfer the images of all trivializing
site matrices centered more than $3R$ from its boundary to the
torus. They commute with the complementary generators and form a
full matrix subfactor $A$ of $\mathcal B_\Gamma\otimes E$.
Write $J$ for its relative commutant there. The multiplication
$A\otimes J\to\mathcal B_\Gamma\otimes E$ is a matrix factorization
with inverse spread $O(R)$. To expand an observable on $X$ one
needs matrix units only from the interior factors meeting $X$.
Indeed, for matrix units $e_{ij}$ of their product the coefficients
of $x$ are $x_{ij}=\sum_a e_{ai}x e_{ja}$, so
$x=\sum_{ij}e_{ij}x_{ij}$. These coefficients commute with the
product and with all other interior factors, hence belong to $J$.
Their support is within $2R$ of $X$.

Deep inside the square, the inverse plane map expresses the local
generators of $B_z$ and $E_z$ in the transferred factors. Therefore
$J$ commutes with these generators there and with every $C_z$, so
it is supported on the union of two seam strips of width $O(R)$.
The preceding expansion and the original symbol decomposition
give $J$ an invertible factorization of spread $O(R)$ on the torus.
This restricts to the seam region. For an observable there, trace
the complementary coefficients over the exterior, leaving them
in the commutant of $J$ because $J$ acts only inside.

Collapse the strips to their two center circles, grouping spins
at bounded distance. The two circles meet at one vertex. The
intrinsic distance for nearby sites is $O(R)$ when their torus
distance is $O(R)$, including across the intersection. For all
sufficiently large $L$ the circles can be subdivided into a fixed
number of arcs of lengths arbitrarily large compared with this
spread. The ungraded part of \cite[Proposition~4.65]{KLH2} gives
a decomposition of $J$ into full matrix factors of radius $O(R)$,
independently of $L$. Together with the interior factors, regrouped
at common centers when needed, this gives the required bound.
\end{proof}

\section{The remaining group problem}\label{sec:last}

\subsection{What the embedding leaves undetermined}

Let $K_I=\ker I$. For each odd prime let $a_p$ be the image of
the unique nonzero even-dimensional class in $W(\F_p)$.
Theorem~\ref{thm:embedding} implies
\[
 K_I\cap\HH=\langle u\rangle\oplus\bigoplus_{p>2}\langle a_p\rangle
       \simeq \Z/8\oplus\bigoplus_{p>2}\Z/2,\qquad
 G_3/\HH\simeq K_I/(K_I\cap\HH).
\]
Indeed $\HH$ already surjects onto $V$, so every coset modulo
$\HH$ has a representative in $K_I$. In particular the question
of exhaustiveness reduces to a question about the kernel.

Write $V=E_0\oplus V'$ with
\[
 E_0=\F_2[2]\oplus\bigoplus_{p\equiv1\ (4)}\F_2[p],
 \qquad V'=\bigoplus_{p\equiv3\ (4)}\F_2[p].
\]
Here $\F_2[p]$ denotes the span of the indicated square class.
The lifts $s-u$ and $x_{p,1}$ of the basis of $E_0$ have order two.
Setting $G'_3=I^{-1}(V')$ gives
\[
 G_3\simeq E_0\oplus G'_3,\qquad
 0\longrightarrow K_I\longrightarrow G'_3
       \xrightarrow{I} V'\longrightarrow0 .
\]
For $v\in V'$ the class of $2\tilde v$ modulo $2K_I$ is
independent of the lift $\tilde v$ and additive in $v$. The
sequence splits precisely when this map vanishes, since one can
then adjust each basis lift to have order two. On the prime basis
its values are $a_p\bmod 2K_I$. Inside $\HH$ these elements are
independent even modulo $2(K_I\cap\HH)$.
Indeed, for $p\equiv3\pmod4$ one has $a_p=2x_{p,1}$, while for
$p\equiv1\pmod4$ the class $a_p$ is the sum of the two different
lines. The calculation leaves
open whether there are additional divisibilities in $K_I$.

\subsection{Components and higher homotopy}
Let $\mathcal E$ denote the spatial spectrum indexed with
$\mathbf Q^*(\Z^n)$ at level $n$. In these conventions the relation
of Ji and Yang gives
\[
 \pi_k\mathbf Q^*(\Z^d)=G_{d-k}\quad(0\le k\le d),
 \qquad G_d=\pi_{-d}\mathcal E .
\]
Equivalently one may take the line as the zeroth level by suspending
$\mathcal E$ once, in which case $G_d=\pi_{1-d}(\Sigma\mathcal E)$.
The connected part in dimension $d$ remembers lower-dimensional
groups. For example $\pi_1\mathbf Q^*(\Z^4)=G_3$,
$\pi_2\mathbf Q^*(\Z^4)=0$ and $\pi_3\mathbf Q^*(\Z^4)=G_1$.
The component group $G_4$ is a new coefficient. To see the limitation of the
loop equivalences, take the direct sum of a spectrum with
$\Sigma^{-4}HA$, where $HA$ is the Eilenberg--Mac Lane spectrum
of an abelian group $A$. In the associated sequence of infinite
loop spaces the added summand is contractible at levels $0$
through $3$ and contributes $A$ to the components at level $4$.

The delooping input is \cite[Theorem~5.11]{JY}. In even dimensions
Theorem~\ref{thm:weyl} rules out a Weyl Clifford representative
of any nonzero component. In higher odd dimensions the prime groups
in \eqref{eq:prime-source} bound the possible Weyl contribution.
The argument identifying their full image in dimension three uses
specifically the one-dimensional collar. The appendix computes a
separate test for a proposed non-Clifford example in dimension four.

\subsection{Finite witnesses for stable triviality}
In all dimensions $d\ge2$, a second finite description uses bulk
gates directly. Use the cubical metric and the
constant $c_d=2^{4d+6}$ of \cite[Theorem 6.1 and Remark 6.2]{KLH2}.
Take integer upper bounds for spreads.

\begin{proposition}
Let $\alpha$ have spread $r$. Then $[\alpha]=0$ if and only if there
are a finite ancillary system and a finite circuit $D$ supported in
a finite region, of sum of layer diameters $b$, such that
\[
  D\big|_{\mathcal A(B_L)}
       =(\alpha\otimes\id)\big|_{\mathcal A(B_L)},\qquad
  L\ge c_d\max(1,r+b).
\]
Use the full stabilized algebra on the ball $B_L$ in this equality.
\end{proposition}
\begin{proof}
For necessity take the causal neighborhood of a sufficiently large
ball in a global stable circuit. Its finitely many relevant gates
and ancillary factors suffice. The sum of layer diameters cannot
increase. Conversely $D^{-1}(\alpha\otimes\id)$ has spread at most
$r+b$ and fixes the ball pointwise, so the hole theorem applies.
\end{proof}

By Lemma~\ref{lem:period} every class has a periodic representative.
One can thus take as generators periodic rules with finite
period cell and finite forward and inverse tables on matrix units.
Their defining relations can be given by the preceding witnesses
for finite stacks of rules and inverses. For algebraic entries this
gives a search procedure that halts on every true equality. Enumerate
the finite regions, ancillary dimensions, gate supports and layerings.
For each shape the unitarity constraints and required equalities
are finitely many polynomial equations over real algebraic numbers
after separating real and imaginary parts. Real closed field
quantifier elimination decides their feasibility. The absence of a
witness up to a given size does not imply nontriviality. No bound
on the witness size and no decomposition of all $G_d$ follows.

\clearpage
\appendix
\section{A boundary swap in four dimensions}\label{sec:fourdim}

A four-dimensional automorphism gives a three-dimensional automorphism
by swapping two copies on one side of a hyperplane. A nonzero class
on the hyperplane would obstruct stable triviality of the original
automorphism. We evaluate this test on the explicit $w_2w_3$
separator and flipper construction of \cite[\S5]{SW}. For the
broader setting of gravitational anomalies and proposed higher
dimensional automata see \cite{CH,FHH}.

\subsection{The half-space operation}

Write $S_+$ for the on-site exchange of the two copies at sites with
nonnegative last coordinate. For a QCA $\alpha$ in dimension $d$ put
$A=\alpha\otimes\alpha$. The automorphism $A S_+ A^{-1} S_+^{-1}$
is supported on a strip of finite width, because $A$ commutes with
the full exchange. Group each column of the strip into one site.
Greater widths add identity factors.

\begin{proposition}\label{prop:stripoperation}
For $d\ge 2$ the formula
\[
 h_d([\alpha])=[A S_+ A^{-1} S_+^{-1}]
\]
defines a homomorphism $G_d\to G_{d-1}[2]$, where $[2]$ denotes
the subgroup killed by two. For a pump of a factor $\mathcal B$,
its value is the class of the exchange of the two copies of
$\mathcal B$ with both commutants fixed.
\end{proposition}

\begin{proof}
Conjugation by a bulk automorphism preserves the strip class by
Lemma~\ref{lem:strip}. Write $c(A,S)=ASA^{-1}S^{-1}$. The identity
$c(AB,S)=A c(B,S) A^{-1}c(A,S)$ and the conjugation observation
give additivity under composition. If $\alpha$ is a single circuit
layer, only doubled gates crossing the cut contribute and these give
a strip circuit. Stabilization adds an identity, and stacking is
additive by construction. Moreover
\[
 c(A,\gamma S_+)=A\gamma A^{-1}c(A,S_+)\gamma^{-1}.
\]
Thus we can use any implementation of the half-space exchange agreeing
with $S_+$ off a strip. For a pump, factor the on-site layer exchange
into the exchanges of the pumped factor and its commutant. The first
is translated by one layer and the second stays put. Only a single
factor exchange survives, an involution. For any $A$, the identity
$S_+c(A,S_+)S_+=c(A,S_+)^{-1}$ and Lemma~\ref{lem:strip}
also give the exponent bound directly.
\end{proof}

\begin{theorem}\label{thm:fourdim}
Let $\alpha$ send the bare Pauli generators to the particular dressed
operators in \cite[Eqs.~(163), (171)]{SW}. Then $\alpha^2=\id$ on the
full local algebra. Up to a circuit it acts on the three-cell qubits
alone, and $h_4([\alpha])=0$.
\end{theorem}

We give a proof on the infinite cubical lattice. The first step realizes
the reduced automorphism by finite differences of a cochain expression.
The second step implements the full swap by commuting gates chosen so
that the doubled automorphism fixes one part of the circuit. In the
commutator the remaining phases cancel away from the cut.

\subsection{Cochains and the fixed operators}

Use cellular cochains over $\F_2$ on the unit cubes of $\mathbb R^4$.
A letter $v,e,f,t,c$ denotes a vertex, edge, face, three-cell or
four-cell, respectively, and also its indicator cochain. The symbol
$\int$ sums a finitely supported four-cochain. We use the cubical
products of \cite{CT} as in \cite[\S2, Eq.~(5)]{SW}, with $\cup_0=\cup$,
$\cup_{-1}=0$ and
\begin{equation}\label{eq:fourcup}
 \delta(x\cup_i y)=\delta x\cup_i y+x\cup_i\delta y
                     +x\cup_{i-1}y+y\cup_{i-1}x .
\end{equation}
For clarity, the properties of the cubical formula used below are
as follows. Each term on a cube uses two of its faces whose varying
coordinate sets cover the cube and share exactly $i$ directions.
For two $k$-cochains $\cup_k$ is pointwise multiplication on $k$-cells.
In the ordinary top-degree pairing $\int x\cup y$ complementary
elementary cells pair by a bounded-displacement permutation.
Order matters. Write $e_t$ for the unique edge with
$\int e_t\cup t=1$ and $\bar e_t$ for the one with $\int t\cup\bar e_t=1$.
For example, if $v$ pairs with $c$ by $\int v\cup c=1$, then
\begin{equation}\label{eq:fouredge}
 \sum_{t\subset\partial c}e_t=\delta v .
\end{equation}
Pairing on the right against any three-cell $s$ gives $(\delta s)(c)$
on both sides by \eqref{eq:fourcup}.

There are $A$ qubits on faces and $B$ qubits on three-cells.
Write $X^B_x$ for the product of $X$ operators selected by the
three-cochain $x$ and likewise for other Pauli products. Define
\begin{equation}\label{eq:fourwords}
\begin{aligned}
 G_f&=X^B_{\delta f}\prod_s (Z_s^B)^{\int s\cup_2\delta f},
 & C_f&=\prod_{f'}G_{f'}^{\int f\cup f'},\\
 P_t&=X_t^B\prod_s (Z_s^B)^{\int t\cup_2 s},
 & V_c&=\prod_{t\subset\partial c}Z_t^B .
\end{aligned}
\end{equation}
Here $s$ runs over three-cells. Each $P_t$ commutes with every $G_f$,
since both overlaps have exponent $\int t\cup_2\delta f$.
Also $[V_c,G_f]=0$ by $\delta^2 f=0$.

\begin{lemma}\label{lem:fourflux}
The $G_f$ are commuting involutions. The commuting signs $C_f$
satisfy
\[
 \prod_{f\subset\partial t}C_f=1,\qquad
 Z_t^B C_f Z_t^B=(-1)^{(\delta e_t)(f)}C_f .
\]
\end{lemma}

\begin{proof}
For a finite face cochain $\mu$ put
$q(\mu)=\int(\mu\cup\mu+\mu\cup_1\delta\mu)$.
For a single face $f$, $q(f)=0$ since the faces in $f$ and $\delta f$
share two directions. By \eqref{eq:fourcup} and integration by parts,
\[
 q(\mu+\nu)+q(\mu)+q(\nu)=\int\delta\mu\cup_2\delta\nu .
\]
Indeed the right side is $\int(\mu\cup_1\delta\nu+\delta\nu\cup_1\mu)$,
and expanding the second term gives the other three cross terms.
Thus the signed Pauli word
$(-1)^{q(\mu)}X^B_{\delta\mu}\prod_s(Z_s^B)^{\int s\cup_2\delta\mu}$
is multiplicative in $\mu$, since its polarization cancels the
Pauli reordering sign. Its values on single faces are $G_f$.

In the boundary product of the $C_f$ the exponent at $G_{f'}$ is
\[
 \sum_f(\delta f)(t)\int f\cup f'
 =\sum_f\left(\int f\cup\delta\bar e_t\right)\left(\int f\cup f'\right)
 =(\delta\bar e_t)(f').
\]
The last step uses the permutation pairing. Taking
$\mu=\delta\bar e_t$ gives the identity word, since $q(\mu)=0$ by
integration by parts. The commutation exponent with $Z_t^B$ is
$\sum_{f'}(\int f\cup f')(\delta f')(t)$.
Replacing $(\delta f')(t)$ by $\int\delta e_t\cup f'$ gives
$(\delta e_t)(f)$ by the same permutation pairing.
\end{proof}

\subsection{An involution on the three-cell qubits}

In local joint spectral calculus write $C_f=(-1)^{a(f)}$.
Lemma~\ref{lem:fourflux} gives $\delta a=0$ and conjugation by $Z_t^B$
changes $a$ to $a+\delta e_t$. Identities of local functions below may
be checked on the joint spectrum of the abelian algebra generated by
the $C_f$. Every such character gives a closed $a$.
The sign function in \cite[Eq.~(162)]{SW} is
\begin{equation}\label{eq:fourF}
 F_e(a)=(-1)^{\int [a\cup(e\cup_1\delta e)
             + e\cup(a\cup_1a)+a\cup(a\cup_2\delta e)]}.
\end{equation}

\begin{lemma}\label{lem:fourtel}
For a finite edge cochain $p$ order its support and let $p_{>e}$ be
the sum of the later edges. For every closed $a$, the sign
\[
 F_p(a)=\prod_{e\in\operatorname{supp}p} F_e(a+\delta p_{>e})
\]
is independent of the order. It satisfies
$F_p(a+\delta p)=F_p(a)$ and $F_{\delta v}(a)=1$.
\end{lemma}

\begin{proof}
Contractibility gives $a=\delta b$ for an unrestricted one-cochain $b$.
Set $\phi(b)=b\cup(\delta b\cup_1\delta b)$. We claim that
\[
 F_p(a)=(-1)^{\int [\phi(b+p)+\phi(b)]}.
\]
Only the difference is integrated, and it has finite support.
For $p=e$ expand and use
\[
 a\cup_1\delta e+\delta e\cup_1 a+\delta e\cup_1\delta e
   =\delta(a\cup_2\delta e+e\cup_1\delta e+e\cup e).
\]
Integration by parts gives the exponent
\[
 \int\left[e\cup(a\cup_1a)
 +(a+\delta e)\cup(a\cup_2\delta e+e\cup_1\delta e+e\cup e)\right].
\]
Here $e\cup e=0$. Both $a\cup_2\delta e$ and $e\cup_1\delta e$
are supported on faces containing the direction of $e$. Their
ordinary cup products with $\delta e$ vanish by complementarity.
The remaining expression is \eqref{eq:fourF}. Telescoping the
elementary differences proves the claim and order independence.
Replacing $b$ by $b+p$ interchanges the two terms. For $p=\delta v$
the exponent reduces to $\int\delta v\cup(a\cup_1a)=0$, since
$\delta(a\cup_1a)=0$.
\end{proof}

The $P_t,Z_t^B$ generate the three-cell algebra. Define
\begin{equation}\label{eq:fourbeta}
 \beta(P_t)=P_t,\qquad \beta(Z_t^B)=Z_t^B F_{e_t}(a).
\end{equation}
These assignments give a local endomorphism. Indeed, moving all bare
$Z^B$ factors to the left in a product of distinct images yields the
sign $F_p(a)$ of Lemma~\ref{lem:fourtel}. Thus the images commute
and square to one. The mixed relations hold since $P_t$ commutes
with all $C_f$. These relations together with the unchanged relations
among the $P_t$ suffice, as one recovers each $X_t^B$ by multiplying
$P_t$ on the right by its bare $Z^B$ decoration. In particular the
recovered images of $X_t^B,Z_t^B$ obey the Pauli relations.

By \eqref{eq:fouredge} and Lemma~\ref{lem:fourtel},
$\beta(V_c)=V_c$. Compare $G_f$ with an ordered product of $P_t$
over $\delta f$. Apart from a scalar their ratio is a $Z^B$ word
with exponent at $s$ equal to
\[
 \int(s\cup_2\delta f+\delta f\cup_2s)
 =\int\delta s\cup_3\delta f
 =\sum_c(\delta s)(c)\int c\cup_3\delta f .
\]
The word is therefore a product of the $V_c$. It follows that $\beta$
fixes each $G_f$ and each $C_f$, so the signs in \eqref{eq:fourbeta}
are fixed. Thus $\beta^2=\id$, proving inverse locality as well.

Extend $\beta$ by the identity on the face qubits. Define the circuit
\[
 U=\prod_f U_f,\qquad
 U_f=\frac{1+X_f^A}{2}+\frac{1-X_f^A}{2}C_f .
\]
As throughout this section, a product of commuting local gates with
uniformly bounded overlap denotes the circuit action obtained by
finite coloring. Here the gates are involutions fixed by $\beta$.
Conjugation fixes $X^A,P_t,C_f$, sends $Z_f^A$ to $Z_f^A C_f$ and,
by Lemma~\ref{lem:fourflux}, sends $Z_t^B$ to $Z_t^B X^A_{\delta e_t}$.
Consequently $\alpha=\Ad_U\circ\beta$ fixes $P_t,X_f^A$ and has
\[
 \alpha(Z_f^A)=Z_f^A C_f,\qquad
 \alpha(Z_t^B)=Z_t^B X^A_{\delta e_t}F_{e_t}(a).
\]
These are exactly \cite[Eqs.~(162)--(163)]{SW}. Recovering
$\alpha(X_t^B)$ from $P_t$ gives the ordered product of $P_t$
with the dressed $Z^B$ decoration of \cite[Eq.~(171)]{SW}.
Since $\Ad_U$ and $\beta$ are commuting involutions, this proves the
first two assertions of Theorem~\ref{thm:fourdim}.

\subsection{A swap adapted to the fixed operators}

It remains to evaluate $h_4([\beta])$. The reason for using a different
implementation of the swap is that the two copies of $a$ can then be
compared using operators fixed by $\beta\otimes\beta$. Rephase
\[
 Q_t\ \propto\ P_t\prod_c V_c^{\int c\cup_3 t}
\]
to obtain Hermitian involutions. They are fixed by $\beta$, commute
with all $C_f$, and $G_f$ is proportional to
$\prod_t Q_t^{(\delta f)(t)}$ by the preceding calculation.
The commutation exponent of $Q_s,Q_t$ is
\begin{align*}
 \omega_{st}
 &=\int(s\cup_2t+t\cup_2s+\delta s\cup_3 t+\delta t\cup_3 s)\\
 &=\int(s\cup_3\delta t+\delta t\cup_3 s)
   =\int\delta s\cup_4\delta t
   =\sum_c(\delta s)(c)(\delta t)(c).
\end{align*}
Here we applied \eqref{eq:fourcup} twice. Thus the sign counts common
endpoints of the dual edges. In particular $\omega_{ss}=0$.

Use primes for the second copy, with identical phase choices. The operators
\[
 L_t=Q_tQ'_t=(-1)^{l_t},\qquad R_t=Z_t^B(Z_t^B)'=(-1)^{r_t}
\]
all commute, since the commutation signs occur twice.
Identify $l_t$ with the bit $l(e_t)$. Both $C,C'$ commute with all $L$,
and in this joint calculus one has
\begin{equation}\label{eq:fourcompare}
                        a'=a+\delta l .
\end{equation}
In fact $C_f$ is a scalar times a product of $Q_t$ with exponents
$(\delta e_t)(f)$ by the permutation pairing and the last calculation
in Lemma~\ref{lem:fourflux}. The four three-cells in this product
are the coboundary of the face paired with $f$ and form a dual square.
The four adjacent pairs anticommute and the opposite pairs commute.
Hence the ordered word is Hermitian, and its scalar is a real sign.
This sign cancels in $C_f C'_f$, leaving the product of $L_t$ around
the boundary of $f$ as required.

Let $\varepsilon_c$ alternate between $+1$ and $-1$ on adjacent
four-cells. The circuits
\[
 W=\prod_t R_t^{l_t},\qquad
 D=\prod_c i^{\varepsilon_c(1-V_cV'_c)/2}
\]
commute because $V_cV'_c=\prod_{t\subset\partial c}R_t$.
The first gate applies $R_t$ when $L_t=-1$ and acts trivially otherwise.
Conjugation by $W$ exchanges $Z_s^B$ with $(Z_s^B)'$, since $Z_s^B$
flips just $l_s$. The operator $Q_s$ flips $r_s$ and the $l_t$ with
$\omega_{st}=1$. The change of the exponent $\sum_t l_t r_t$ on the
affected gates gives
\[
 W Q_s W^*=Q_s L_s\prod_t R_t^{\omega_{st}}
           =Q'_s\prod_t R_t^{\omega_{st}} .
\]
Conjugation by $D$ supplies the same extra factor on $Q'_s$. Indeed,
write $b_c=(1-V_cV'_c)/2$ for the parity bit at $c$. Flipping $r_s$
contributes $i^{\varepsilon_c(1-2b_c)}$ at each of the two four-cells
incident to $s$. Their checkerboard signs are opposite, leaving the
product of their $(-1)^{b_c}$, precisely $\prod_t R_t^{\omega_{st}}$.
Both circuits are symmetric in the two copies. Since $Q_t,Z_t^B$
generate the full algebra, $WD$ implements the full exchange.

\subsection{Cancellation at the cut}

Put $B=\beta\otimes\beta$. Retain the gates of $W,D$ indexed by cells
on the positive side of the cut to obtain $W_+,D_+$. By
Proposition~\ref{prop:stripoperation} we may use $W_+ D_+$ in place
of the on-site half-space swap. Every $D$ gate is fixed by $B$,
so only the commutator with $W_+$ remains.

First restrict $W$ to a finite set $I$ of three-cells. On a joint
eigenspace of the $L_t$ for $t\in I$, let $p(e_t)=l_t$ for $t\in I$
and set $p=0$ elsewhere. Then $W_I$ applies the two copies of
$Z(p)=\prod_t (Z_t^B)^{p(e_t)}$. The sector projections are fixed by
$B$ and commute with the doubled word $Z(p)Z'(p)$.
By \eqref{eq:fourbeta}, $\beta(Z(p))=Z(p)F_p(a)$.
Consequently $B(W_I)W_I^{-1}$ is a function of $L,C,C'$. Its value is
\begin{equation}\label{eq:fourcancel}
 F_p(a)F_p(a')=F_p(a)F_p(a+\delta q),\qquad q=l+p .
\end{equation}
For the first expression use $F_p(a+\delta p)=F_p(a)$ in both copies
to move the signs past the bare words. For the second, use
\eqref{eq:fourcompare} and the same identity at $a'$.
All of these statements involve only finite spectral projections.

Use the same lexicographic order in both factors on the right of
\eqref{eq:fourcancel}. For each retained edge $e$ the corresponding
product of signs is
\[
 \left[
 F_e(a+\delta p_{>e})F_e(a+\delta p_{>e}+\delta q)
 \right]^{p(e)} .
\]
It is one unless $e$ lies a bounded distance from $I^c$,
because $q$ vanishes on $I$. It is a local function of the commuting
operators $L,C$, since only nearby later edges occur in the argument.
Exhaust the half-space by finite boxes. For each local observable the
gates at the remote box faces eventually commute with it and with
every other gate. The remaining gates stabilize to a family along
the cut with bounded support and bounded overlap. Coloring this family
gives a circuit on an enlarged strip. This proves $h_4([\alpha])=0$
and completes the proof of Theorem~\ref{thm:fourdim}.

The calculation leaves two possibilities for the cyclic subgroup
generated by this completion, namely $0$ and $\Z/2$. A vanishing swap
cannot distinguish them. The characteristic number on the Wu manifold
in \cite[Eq.~(C.24)]{SW} supplies a candidate obstruction. Using it
here would require the separate microscopic response identification
discussed in \cite[\S9]{SW}.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used extensively to develop the
arguments, search the literature, draft and revise the manuscript,
and perform exploratory finite-lattice checks. The proofs are
mathematical arguments independent of those checks. They have not
been formally verified.

\end{document}